\documentclass[11pt]{article}
\usepackage[a4paper,margin=29mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,microtype,tikz,array}
\usepackage[hidelinks,pdfencoding=auto]{hyperref}
\usepackage{bookmark}
\ifdefined\pdfinfoomitdate \pdfinfoomitdate=1 \pdftrailerid{} \fi
\hypersetup{pdfauthor={Obinna Okechukwu},pdftitle={Hadamard and diagonal grades of Apéry-like and Franel sequences},pdfsubject={Hadamard factorization of power series},pdfkeywords={Hadamard grade, rational diagonals, algebraic power series}}
\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\newcommand{\step}[1]{\par\smallskip\noindent\textbf{#1}\enspace\ignorespaces}
\newcommand{\C}{\mathbb C}\newcommand{\Q}{\mathbb Q}\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\mathbb T}
\newcommand{\hg}{\operatorname{hg}}\newcommand{\dg}{\operatorname{dg}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\diag}{\operatorname{Diag}}
\newcommand{\CT}{\operatorname{CT}}
\newcommand{\bK}{\overline K}

\newcommand{\PP}{\mathbb P}

\newcommand{\OO}{\mathcal O}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\tr}{\operatorname{tr}}

\newcommand{\End}{\operatorname{End}}

\title{Hadamard and diagonal grades of Ap\'ery-like and Franel sequences}
\author{Obinna Okechukwu}
\date{}
\begin{document}
\maketitle
\begin{abstract}
The diagonal grade of a series counts the variables in a minimal rational diagonal representation, less one. Its Hadamard grade counts the algebraic factors in a shortest coefficientwise product. Harder and Kramer-Miller obtained equal grades in every positive degree for hypergeometric examples and diagonal grade three for Ap\'ery's series for $\zeta(3)$.

We determine both grades for the fifteen sporadic Ap\'ery-like sequences of Zagier, Almkvist and Zudilin, and Cooper. Six have grades $(2,\infty)$ and nine have grades $(3,\infty)$. Even among order-two recurrences satisfying Lucas congruences at every prime, central binomial twists of the central Delannoy numbers and the cubic Franel numbers realize $(d,d)$ and $(d,\infty)$, respectively, for every $d\ge2$.

For every $s\ge3$, the Franel series $\sum_{n\ge0}\sum_{k=0}^n\binom nk^s z^n$ has grades $(s-1,\infty)$. Building on Nguyen-Dang's determination of the recurrence order, we obtain the minimal differential order $\lfloor(s+1)^2/8\rfloor$ and the local monodromy at zero and infinity. The largest pole of a recurrence transfer matrix gives a lower bound on diagonal grade. The spread of its elementary orders survives scalar twists and obstructs finite Hadamard factorizations.
\end{abstract}


\section{Introduction}
The two sequences
\[
 \sum_{k=0}^n\binom nk^3,\qquad
 \binom{2n}n [z^n](1-6z+z^2)^{-1/2}
\]
have integer coefficients and satisfy Lucas congruences at every prime. Each has a three-variable rational diagonal as its generating series. For the second sequence the displayed formula gives two algebraic factors immediately. For the first, even allowing any finite number of algebraic factors over $\C$ does not suffice.

For a series $f$, write $\hg(f)$ for the least positive number of algebraic series over $\C(z)$ whose coefficientwise product is $f$, or $\infty$ if none exists. Write $\dg(f)$ for the least $d$ such that $f$ is the diagonal of a rational function over $\Q$ in $d+1$ variables, regular at the origin. The diagonal retains the coefficient of $X_0^n\cdots X_d^n$ as the coefficient of $z^n$. We record the grades in the order $(\dg,\hg)$.

\begin{mainthm}\label{mainG}
For every integer $s\ge3$,
\[
 F_s(z)=\sum_{n\ge0}\sum_{j=0}^n\binom nj^s z^n,\qquad
 (\dg(F_s),\hg(F_s))=(s-1,\infty).
\]
\end{mainthm}
\begin{mainthm}\label{mainD}
The fifteen sporadic sequences of Table~\ref{sporadic} have grade pair $(2,\infty)$ in the six quadratic cases and $(3,\infty)$ in the nine cubic cases. Their series are algebraic modulo every prime.
\end{mainthm}
\begin{mainthm}\label{mainP}
Let $D_n=[z^n](1-6z+z^2)^{-1/2}$. For $d\ge1$ the series
\[
 E_d(z)=\sum_{n\ge0}D_n\binom{2n}{n}^{d-1}z^n
\]
has grade pair $(d,d)$. For $d\ge2$ the pairs for $E_d$ and $F_{d+1}$ persist on every arithmetic progression of positive step.
\end{mainthm}

These families realize both behaviours at every diagonal grade $d\ge2$ among integer sequences satisfying Lucas congruences. Allouche and Mend\`es France \cite{amf} asked how finite Hadamard grade relates to algebraicity of reductions and how it behaves under ordinary arithmetic operations. Harder and Kramer-Miller \cite[Corollary 2.7, Lemma 3.2 and Example 3.9]{hkm} used local monodromy to bound diagonal grade, obtaining in particular grade three for Ap\'ery's sequence for $\zeta(3)$. Their Corollary 3.4 already supplies examples with equal grades in every positive grade. In Theorem~\ref{mainP} this equality occurs at fixed shift rank two and fixed width two. Theorem~\ref{mainD} gives unconditional witnesses to strict inclusion in rational diagonals, a conclusion considered under two conjectures in \cite[Remark 4.2]{hkm}.

There is a comparison even at fixed recurrence order. For $d\ge2$, multiply the cubic Franel numbers by $\binom{2n}{n}^{d-2}$ and the central Delannoy numbers by $\binom{2n}{n}^{d-1}$. Both resulting sequences have minimal recurrence order two and obey Lucas congruences at every prime. Their diagonal grades agree, but only the second has finite Hadamard grade. We verify this directly in Section~\ref{s17.2}.

For rational hypergeometric parameters Rivoal and Roques \cite[Theorem 2]{rr} obtained a conditional lower bound for Hadamard grade in terms of the excess of integral lower parameters. In a scalar recurrence this excess is the forward pole order at the integer class. Passing to matrices gives a second quantity, the spread of the elementary orders, which a scalar recurrence cannot detect.

\subsection{What a recurrence can detect}
A diagonal formula supplies an upper bound. To prove a matching lower bound we take a recurrence across all the singular steps in one translate class. A pole of order $b>1$ forces a logarithm of degree at least $b-1$ at zero for a regular singular equation. The longest logarithmic chain limits how few variables can occur in a diagonal. This comparison needs no prior computation of a minimal differential operator.

A scalar multiplier can change the pole order. It shifts all elementary orders equally, however, and leaves their spread unchanged. To use that observation one has to explain why a product of several arbitrary algebraic series should behave like a scalar twist of just one. The factor lemma supplies the explanation. In the projective coordinate of the recurrence, a moving point of multiplicity one cannot be distributed among several divisors with nonnegative multiplicities.

\begin{center}\small
\begin{tabular}{@{}p{.32\linewidth}p{.52\linewidth}r@{}}\toprule
Question & Result & Section\\\midrule
Factorization & At most one exceptional factor per section & \ref{factor}\\
Local obstructions & Pole and width bounds & \ref{transfers}\\
Three-term recurrences & Degree and exponent tests & \ref{three}\\
Sporadic families & Minimal diagonals and reductions & \ref{spor}\\
Finite grades & Delannoy twists of width two & \ref{sharp}\\
Catalogues & 36 Zagier and 69 degree-two entries & \ref{catalogues}\\
Higher rank & Projective criterion and projector tests & \ref{projective}\\
Binomial sums & Franel grades, twists and mixed sums & \ref{moments}\\
Differential equations & Exact order and end spectra & \ref{orders}\\
Rational operations & Failure of closure for sums and products & \ref{operations}\\\bottomrule
\end{tabular}
\end{center}

\subsection{Two further consequences}
Franel \cite{fr} studied the sums of cubes and fourth powers and proposed a general recurrence length. Perlstadt \cite{perl} gave four-term recurrences for powers five and six. Cusick \cite{cus} proposed a general construction. Stoll \cite{stoll} proved the upper bound $\lfloor(s+1)/2\rfloor$ on the shift order. Constructing a recurrence of this order leaves open whether some recurrence with fewer shifts exists.

The recurrence order and the differential order need not agree. Straub and Zudilin \cite[Theorem 1.1]{sz} obtained the matching lower bound for recurrences produced by creative telescoping. Nguyen-Dang's preprint \cite{nd} gives the unrestricted minimal recurrence order $\lfloor(s+1)/2\rfloor$ and irreducibility. We give the arguments needed for the moment system in Sections~\ref{s12.3}--\ref{s12.4}. The differential question instead allows arbitrary shift span.

\begin{mainthm}\label{mainJ}
For $s\ge3$ put $m=\lfloor(s+1)/2\rfloor$ and $a_i=s-1-4i$ for $0\le i<m$. The minimal homogeneous differential equation of $F_s$ has order
\[
                       N=\sum_i\max(a_i,0)
                            =\left\lfloor\frac{(s+1)^2}{8}\right\rfloor .
\]
At zero the monodromy is unipotent with exactly the blocks of sizes $a_i>0$. At infinity it has unipotent blocks of sizes $-a_i$ for $a_i<0$. For even $s$ it has in addition one simple block for each eigenvalue $e^{2\pi i j/s}$ with $j=1,3,\ldots,s-1$.
\end{mainthm}

\begin{mainthm}\label{mainC}
Put $A=\sum_{n\ge0}(3n)!z^n/(n!)^3$ and $B=(1-27z)^{-1}$. Then
\[
                    \hg(A)=2,\qquad \hg(A+B)=\hg(AB)=\infty .
\]
In particular addition of a rational series and ordinary multiplication by a rational series can each take finite grade to infinity.
\end{mainthm}

The examples in Theorem~\ref{mainC} use a single rational operand. The ordinary product convolves coefficients, whereas the definition of grade multiplies coefficients with matching indices. This distinction accounts for the separate argument in Section~\ref{operations}.

\section{Preliminaries}\label{pre}

\subsection{Sections and signed orders}\label{s1}
We ignore finitely many coefficients when taking ratios. Changing finitely many coefficients preserves algebraicity. In a product we can prescribe all factors at the exceptional indices, setting all but one to $1$. Taking coefficients in one residue class preserves algebraicity by averaging $F(\zeta z)$ against powers of roots of unity, dividing by a monomial, and substituting $z^{1/m}$. Conversely we can interleave algebraic series by $\sum_{r=0}^{m-1}z^rF_r(z^m)$.

Write the ratio of the eventually nonzero sequence $c_n$ as
\[
 \frac{c_{n+1}}{c_n}=\lambda\prod_a(n+a)^{e(a)},\qquad
 \lambda\ne0,\quad e(a)\in\Z
 \tag{1}\label{e1}
\]
where $e$ has finite support and the input $a$ are rational. Auxiliary factors may initially have complex parameters. Algebraic series with such a ratio have $\sum e=0$. Indeed an excess on top gives radius zero, and an excess below gives an entire algebraic function, hence a polynomial by the polynomial growth bound from its equation. A product of finitely many algebraic series coefficientwise has exponentially bounded coefficients. On common progressions the reciprocal theorem below allows the same balance test to be applied factor by factor.

\step{Signed data.} On $\T=\Q/\Z$ set $v(x)=\sum_{a\equiv x} e(a)$ and $h=-v(0)$. Representatives of points on the circle are in $[0,1)$. A nonzero function $w$ of finite support is admissible if $w(0)=-1$ and after multiplying positions by any unit modulo a common denominator, the nonzero signs in order from $0$ alternate cyclically
\[
 -1,\ +1,\ -1,\ +1,\ \ldots,\ -1,\ +1 .
\]
One can enlarge the common denominator freely. Every unit modulo a divisor lifts to a unit modulo the larger modulus by the Chinese remainder theorem.

For nonempty balanced data of a rational-ratio sequence, any algebraic factorization on a common progression of step $m$ gives a sum of admissible rows with total $v(mx)$. Each nonempty row contributes $-1$ at zero, so exactly $h$ rows are nonempty. We recall the two inputs to this count.

\subsection{Two hypergeometric inputs}\label{s4.1}
Call a sequence recurrent if its shifts span a finite-dimensional space over $K=\C(n)$, modulo eventual equality. Equivalently it satisfies a nontrivial polynomial recurrence. Coefficients of algebraic series are recurrent by differentiation and coefficient extraction. Recurrent sequences are closed under products, by multiplying bases.

\step{Reciprocal theorem.} By van der Put and Singer \cite{vps}, in the formulation of Petkov\v{s}ek and Zakraj\v{s}ek \cite{pz}, if an eventually nonzero sequence and its reciprocal are recurrent, then on each residue class of some common step it has rational successive ratio. In a factorization $\prod_i y_i=c$ satisfying \eqref{e1}, each factor is eventually nonzero and
\[
             1/y_i=(1/c)\prod_{j\ne i}y_j .
\]
Here $1/c$ has rational ratio and hence is recurrent. Take the least common multiple of the resulting steps. Refinement preserves rational ratios by multiplication. Algebraicity of the sections follows from the root-of-unity filter in \S\ref{s1}.

\step{Interlacing.} Up to a scalar and a geometric term, an algebraic series with rational coefficient ratio has tail coefficients
\[
 R(n)\frac{\prod_{a\in U}(a)_n}{\prod_{b\in V}(b)_n},
 \qquad R\in\C(n)^\times .
\]
After cancellation the parameters of $U,V$ may be taken in $(0,1]\cap\Q$ and are disjoint. The signed data are either empty or admissible. This is the reduced interlacing condition of Beukers and Heckman \cite[Theorem 4.8]{bh} after removal of the rational multiplier. For this reduction with complex auxiliary parameters see \cite[\S3]{hexagon:2612.06647v1}. Compare \cite[Theorem 3.5]{fy} for algebraicity of hypergeometric series. On a progression each parameter $a$ gives the classes of $(a+j)/m$ for $0\le j<m$, explaining the pullback above.

\subsection{The empty case}\label{s4.2}

With empty data the rational function $R$ must be a polynomial. Clearing denominators sends the algebraic series to a rational one. Average its branches to a rational solution of that same equation in $\theta$. The difference is killed by a polynomial in $\theta$, hence is a finite sum of fractional powers locally at zero by passing to a finite cover and comparing Laurent coefficients. On a tail $R(n)$ is therefore the coefficient sequence of a rational function and is polynomial by independence of distinct exponentials over $\C(n)$. For that independence clear denominators and apply powers of $\sigma-\lambda$ to eliminate the polynomial multiples of each unwanted $\lambda^n$, where $\sigma$ shifts the index by one.

\section{One exceptional factor on each progression}\label{factor}

\subsection{A product governed by a projective coordinate}\label{s6.1}
If a target has no recurrent reciprocal, the reduction in \S\ref{s4.1} no longer applies. We replace $\C(n)$ by a field with one more variable. The same factor lemma applies to Theorems~\ref{mainD} and~\ref{mainC}.

\step{Sequence components.} Work modulo eventual equality and let $\sigma$ be the shift. Take the $K$-algebra generated by all shifts of the target $f$ and its proposed recurrent factors $y_i$. It is reduced and finitely generated, since shifts of each sequence lie in a finite-dimensional $K$-space. The inverse shift is available on tails. For each generator, a recurrence with both outer coefficients nonzero expresses its predecessor in the span of its forward shifts. Thus the algebra is stable in both directions. There are finitely many minimal primes by Noetherianity, and a power $\sigma^l$ stabilizes all of them. On each component let $E$ denote the fraction field.

There is a small distinction between an identity in a fraction field and an identity of actual sequences. We only evaluate polynomial identities in the generators, after clearing any denominators. On each progression of step $l$, eventually all relations from at least one of the minimal primes hold pointwise. To see this, choose finite generating lists for them. At every sufficiently large index some list vanishes in full, because every product of one generator from each list is eventually zero. Vanishing of one list persists after a step $l$ by the finitely many identities expressing its shifted generators in that ideal. This argument permits passage back from each domain quotient to sequences. Every component occurs on some progression. Multiply one element from each other minimal prime chosen outside the given prime. The product is nonzero, so occurs nontrivially infinitely often, where the given list is the only possible vanishing one. Thus a sequence which is not eventually zero on any progression is nonzero in every component. A sequence and its predecessor cannot both vanish in a component if they are never simultaneously zero on a tail.

\step{Relative closure.} The algebraic closure of $K$ inside $E$ is finite over $K$. Indeed a transcendence basis $T$ gives a bound $[E:K(T)]$ on the degree of each finite subextension. The finite branch locus over the affine $n$-line must be stable under translation by $l$ and is empty. There is no nontrivial connected finite unramified cover of the complex affine line. Thus $K$ is relatively algebraically closed in $E$. The same proof applies to any finite extension of $K$ stable by a lift of a nonzero integral translation.

\begin{lemma}[Tensor lemma] Suppose $F$ is relatively algebraically closed in $E$, of characteristic zero. For finite-dimensional $F$-subspaces $V,W\subset E$, only finitely many lines $Fv$ with $v\in V$ have $v^{-1}\in W$. \end{lemma} \begin{proof}
The claim follows by examining the fibre of multiplication above the line of $1$. Indeed, $E\otimes_F\overline F$ is a domain by regularity. Equivalently, a monic factor over $E$ of an irreducible polynomial over $F$ would have coefficients algebraic over $F$ and hence in $F$.

The kernel of multiplication $V\otimes_F W\to E$ therefore misses the Segre variety of rank-one tensors even after scalar extension. The induced projective morphism has finite fibers. In the linear space above a target line the kernel is a hyperplane, so the fiber is both projective and affine. Apply this to the line of $1$.\end{proof}

\step{Setting.} In each component suppose $t$ is transcendental over $K$, $F=K(t)$ is relatively algebraically closed in $E$, and $\tau=\sigma^l$ acts on $t$ by a fractional linear map over $K$. For every positive multiple $m$ of $l$ write $\rho=\sigma^m$. We require $\rho f/f\in F^\times$ and a closed point $P$ on the projective $t$-line with infinite orbit such that
\[
               \operatorname{div}(\rho f/f)=\rho[P]-[P].                    \tag{2}\label{e10}
\]
Here $\rho$ acts on points by transporting divisors of rational functions, including infinity.

\subsection{Only one factor can carry the moving point}\label{s6.2}
\begin{lemma}[Factor lemma]
Under the hypotheses of \S\ref{s6.1}, if $f$ is nonzero in every component and is a product of finitely many recurrent sequences, there is a common progression length on each of whose residue classes all but at most one factor have rational successive ratio. The exceptional index may depend on the class.
\end{lemma}

\begin{proof}
We first force the factor ratios into $K(t)$ and then follow their divisors under translation. Fix one component. For every $i$, the $\tau$-iterates of $y_i$ span a finite-dimensional space over $F$. So do those of $1/y_i$. In fact
\[
 \frac{1}{\tau^j y_i}=\frac{1}{f}\,\frac{f}{\tau^j f}\prod_{k\ne i}\tau^j y_k ,
\]
where the middle term is in $F$ and the product on the right has finite shift span over $K$. The tensor lemma gives only finitely many lines $F\tau^jy_i$. Since $\tau$ is invertible and semilinear over $F$, a common power $\rho=\sigma^m$ satisfies $D_i=\rho y_i/y_i\in F^\times$ for all $i$.

The ratios $D_{i,j}=\rho^j y_i/y_i$ lie in $F$ and span a finite-dimensional space over $K$ because their numerators do. A common denominator for a basis gives a fixed bound on the pole divisor on the projective line, including infinity. The degree of the zero divisor is bounded too. Write $[D]=\operatorname{div}(D)$. We have
\[
                 [D_{i,j}]=\sum_{b=0}^{j-1}\rho^b[D_i].                    \tag{3}\label{e11}
\]
On a finite orbit, the sum of the coefficients of $[D_i]$ is zero, since otherwise \eqref{e11} grows without bound over whole cycles. Replace $\rho$ by a common power killing these contributions for the finitely many finite orbits meeting the supports. Keep the new notation $D_i$ for the resulting ratios. The bounds persist and \eqref{e10} still holds.

On each infinite orbit, identify $\rho$ with translation on $\Z$. The sum of the coefficients of $[D_i]$ there must again be zero. Otherwise \eqref{e11} has an arbitrarily long interval of the same nonzero coefficient. By partial summation $[D_i]=\rho E_i-E_i$ there for a unique finitely supported integer array $E_i$. It is nonnegative. A negative entry would give a moving pole in $\rho^j E_i-E_i$ outside the fixed pole support for large $j$. Put $E_i=0$ on finite orbits.

Thus $\prod_i D_i=\rho f/f$. By uniqueness on infinite orbits and \eqref{e10}, $\sum_i E_i=[P]$. Thus at most one $D_i$ has a nonzero divisor, and every other $D_i$ is in $K^\times$. For these factors the identities $\rho y_i=D_i y_i$ pass to the corresponding progressions after clearing denominators. Take a common refinement over the components. On it, a factor with nonzero rational successive multiplier is either identically zero on a tail or eventually nonzero. The first option is excluded whenever the target has no eventually zero progression.\end{proof}

\step{Verifying relative closure.} In the applications, the relative algebraic closure $L$ of $F$ in $E$ is finite over $F$ by the same basis argument as before. It is $\tau$-stable. Since $K$ is relatively algebraically closed in $E$, extending constants to $k=\overline K$ gives a field $Lk$ of unchanged degree over $k(t)$. Its geometric branch set is finite and invariant under the induced semilinear action. Here the action extends the translation on $K$ to $k$, acts on $t$ by the prescribed fractional linear map and preserves ramification indices.

\subsection{From a recurrence to a projective line}\label{s6.3}
Consider a nonzero solution on a tail of an invertible rank-two system
\[
 X_n=(a_n,a_{n-1})^{\mathsf t},\qquad X_{n+1}=M(n)X_n,\quad M\in{\rm GL}_2(K).
\]
Write $M_j(n)=M(n+j-1)\cdots M(n)$ and use the coordinate $t=X_2/X_1$. By \emph{no finite orbit} we mean there is no $\alpha\in\mathbb P^1(\overline K)$ with
$\sigma^j\alpha=M_j(n)\cdot\alpha$ for any $j>0$, where $\sigma$ extends translation. The condition is independent of the extension. Indeed a finite solution would generate a finite extension of $K$ stable under $\sigma^j$, by invertibility. By \S\ref{s6.1} it is rational. The point at infinity is already rational.

\begin{proposition} In the absence of a finite orbit, the coordinate $t$ satisfies the hypotheses of the factor lemma for $f=a$. \end{proposition}\begin{proof}
We check transcendence before studying the possible branch points of a finite cover. In each component of \S\ref{s6.1} the two entries of $X$ cannot vanish together, by invertibility on the tail. The resulting projective point satisfies the system under $\tau=\sigma^l$. If it were algebraic over $K$, its field would be a finite translation-stable extension, again giving a rational periodic section. Thus $a$ is nonzero in each component and $t=a_{n-1}/a_n$ is transcendental. This argument allows zeros at individual indices. On every progression the two entries are independent over $K$, since a relation on a progression would give a rational periodic section by comparing consecutive points there.

\step{Why the cover is trivial.} Let $L$ be the relative algebraic closure of $K(t)$ in $E$ and $k=\overline K$. As in \S\ref{s6.2}, $Lk$ is a field with
$[Lk:k(t)]=[L:K(t)]=d$. Normalize $\mathbb P^1_k$ in $Lk$. This gives a connected smooth projective curve $C$ and a finite separable morphism $\pi:C\to\mathbb P^1_k$ of degree $d$. The field automorphism lifting $\tau$ preserves ramification indices, so its induced permutation of the base preserves the finite branch locus. A branch point would have finite orbit. Indeed, if an iterate fixes the point $\alpha$ under transport of divisors, applying that iterate to a local parameter gives exactly $\sigma^{lj}\alpha=M_{lj}\cdot\alpha$. The same reasoning in the chart $1/t$ covers infinity. This contradicts the hypothesis.

Every point $P$ of $C$ therefore has $e_P=1$. In characteristic zero Riemann--Hurwitz gives
\[
 2g(C)-2=d\big(2g(\mathbb P^1)-2\big)+\sum_{P\in C}(e_P-1)=-2d.
\]
Thus $g(C)=1-d\ge0$. Since $d$ is positive it equals one, giving $L=K(t)$.

\step{Divisor identity.} The first row of $M_m$ evaluated on $(1,t)^{\mathsf t}$ is $a_{n+m}/a_n$. This is the denominator of the projective transformation and it cannot cancel by invertibility. Its zero is the transported point $\rho[\infty]$, distinct from infinity by the orbit hypothesis. Its pole is $[\infty]$. This verifies \eqref{e10}, hence the factor lemma applies.\end{proof}

\section{Transfer matrices and local monodromy}\label{transfers}

\subsection{Simple poles from algebraic branches}\label{s7.1}
The exceptional factor in \S\ref{s6.2} can be tested without congruences. The reason is that the Euler operator $\theta=z\,d/dz$ acts diagonally on Puiseux monomials. An algebraic function has no local logarithms, so a squarefree polynomial in $\theta$ suffices to remove any prescribed finite set of powers at once.

\begin{lemma}
If $g$ is algebraic over $\C(z)$, then for integers $B>0$ and $a<B$ there is a nonzero squarefree polynomial $P$ such that
\[
 P(\theta)z^a g\ \in\ \sum_{j\ge B}\C[\theta]z^j g .
\]
The sum denotes finite linear combinations. At infinity the analogous conclusion holds with $a>-B$ and $j\le-B$.
\end{lemma}

\begin{proof}
We may take $g\ne0$. Choose a complex basis $g_1,\ldots,g_s$ of the span of all analytic branches, at an ordinary point, and continue toward zero on a sector. The matrix $W=(\theta^i g_j)_{1\le j\le s,\,0\le i<s}$ is invertible by the Wronskian criterion. Its inverse has algebraic entries with orders bounded below at zero. Fix $L$ so large that multiplying by $W^{-1}$ takes any vector of order at least $L$ to one of order at least $B$.

Take $P(X)$ to be the product of $X-\nu$ over the distinct exponents below $L$ in the finitely many Puiseux expansions of $z^a g_j$. This is a finite product with no repeated roots, even when the same exponent occurs in several branches. Solving the simultaneous equations gives
\[
 P(\theta)z^a g_j=\sum_{i=0}^{s-1}r_i(z)\theta^i g_j,\qquad
                   \ord_0 r_i\ge B .
\]
The $r_i$ are algebraic. Changing branches acts by the same constant invertible matrix on both sides, so uniqueness makes every $r_i$ single-valued and hence rational. The identity holds for $g$ by linearity.

Clear the denominators by a polynomial $Q$ with $Q(0)=1$. The right side then belongs to the indicated sum, since $z^j\theta^i=(\theta-j)^iz^j$. Choose a polynomial $U$ with $UQ=1+z^{B-a}V$ for a polynomial $V$, by truncated inversion. The sum is stable under multiplication by $z$. Multiply by $U$ and subtract $z^{B-a}VP(\theta)z^ag$, which also belongs to the sum. This proves the first assertion. For the second, replace $z$ by $1/z$ and $\theta$ by $-\theta$.\end{proof}

\step{Coefficients.} For a Taylor germ with coefficients $y_n$, the terms $z^j g$ and $\theta g$ represent $y_{n-j}$ and $ny_n$ on a tail. Negative powers of $z$ cause only finitely many exceptional coefficients. Thus a far forward shift can be written in terms of far backward shifts with a common squarefree denominator, and conversely.

\subsection{A transfer matrix test for infinite grade}\label{s7.2}
For an invertible rational matrix $D$ let $\nu_c(D)$ be the minimum order at $n=c$ of its nonzero entries. Put
\[
       w_c(D)=-\nu_c(D)-\nu_c(D^{-1}).
\]
Multiplication on either side by a matrix regular and invertible at $c$ leaves each order unchanged, by applying the inverse for the reverse inequality. Multiplication by any rational scalar other than zero leaves $w_c$ unchanged. For size two,
$w_c(D)=\ord_c\det D-2\nu_c(D)$ by the adjugate formula.

Define $w_c(M;\Z)$ using the transfer of \S\ref{s6.3} from $X_{n-L}$ to $X_{n+L}$ for large $L$, evaluated in the local variable $n-c$. This stabilizes, since only finitely many translates are singular at $c$. It depends only on $c\bmod\Z$. A rational change of basis contributes regular invertible matrices at the two distant ends and has no effect.

\begin{theorem}[Width criterion]
Suppose the two-dimensional system of \S\ref{s6.3} has no finite projective orbit. If $w_c(M;\Z)>2$ at any $c$, every nonzero solution on a tail has infinite Hadamard grade in its first coordinate. The same conclusion holds after multiplication by a sequence with nonzero rational successive ratio.
\end{theorem}

\begin{proof}
First suppose $y$ has algebraic generating series and $Y_n=(y_n,y_{n-1})^{\mathsf t}$ has independent coordinates over $K$ satisfying an invertible rational system. At $c$ use the ring of rational functions regular there. For $L$ sufficiently large, all shifts $y_{n-j}$ with $j\ge L$ are in the span over this ring of $Y_{n-L}$, by backward iteration. By \S\ref{s7.1} applied to $a=-L,1-L$ and $B=L$, both coordinates of $Y_{n+L}$ are in that span after multiplication by a squarefree polynomial for each. Independence gives the unique transfer matrix, so its entries have at worst simple poles. In the reverse direction take the infinity assertion with $B=L$ and use the forward shifts from $Y_{n+L}$. The inverse entries also have at worst simple poles. Hence $w_c\le2$.

Suppose there is a finite factorization. A rational-ratio multiplier can be incorporated by a scalar twist of the system and a rational change of basis for its second coordinate. These preserve projective periodicity and $w_c$. By \S\ref{s6.3} and \S\ref{s6.2}, on a progression $n=mj+r$ one has $a_{mj+r}=b_j y_j$, with $b_j$ eventually nonzero of rational ratio and $y$ algebraic as a series. The empty product for $b$ is allowed.

The system on $X_{mj+r}/b_j$ has the $m$-step matrix times a rational scalar. At $j=(c-r)/m$ its long transfer crosses precisely the same singularities as the original one at $c$, with local parameter multiplied by $m$. Its width is unchanged. Replacing the second coordinate by $y_{j-1}$ is an invertible rational change of basis, since a zero off-diagonal coefficient in the first row of the inverse step would make infinity periodic. Independence follows from \S\ref{s6.3}. This contradicts the algebraic bound.\end{proof}

\subsection{From transfer poles to diagonal grade}\label{s7.3}
Let a sequence span a shift space of finite dimension $r$ over $K=\C(n)$. Use a basis of $r$ consecutive shifts as a column $X_n$. For a class $x\in\C/\Z$ put
\[
   T=T(n,L)\colon X_{n-L}\longmapsto X_{n+L},\qquad
   p_x=-\nu_{-x}(T),\quad q_x=-\nu_{-x}(T^{-1}) .
\]
Here $L$ is sufficiently large. These integers may have either sign. As in \S\ref{s7.2}, they stabilize, are independent of the rational basis, and vanish off a finite set. Their sum is the width. A scalar twist with signed order $v(x)$ in \eqref{e1} subtracts $v(x)$ from $p_x$ and adds it to $q_x$.

\begin{theorem}[Transfer theorem]
Suppose that the minimal homogeneous differential equation of the generating series is regular singular at zero, with largest local monodromy block of size $b_0$. Then $p_x\le b_0$ for all $x$. Independently, if the equation is regular singular at infinity with largest block of size $b_\infty$, then $q_x\le b_\infty$ for all $x$. An ordinary point is allowed, with block size one. In particular a rational diagonal of positive shift rank satisfies
\[
                        \dg(f)\ \ge\ \max_x p_x .
\]
For algebraic series both upper bounds are one, in every positive shift rank.
\end{theorem}

\begin{proof}
Use a full local basis of solutions $g_j$ of the minimal equation, of order $d$. On a sector the Frobenius expansions use powers of $\log z$ of degree at most $b-1$. For integers $a<B$, take the product of $(X-\lambda)^b$ over the distinct exponents in all $z^ag_j$ with real part below a large bound. Write this polynomial as $P$. The exponents lie in finitely many translates of $\Z_{\ge0}$.

Reduce $P(\theta)z^a$ modulo the differential equation by right division, obtaining $\sum_{i<d} r_i(z)\theta^i$ with rational coefficients. The inverse Euler Wronskian has at most power growth on a smaller sector. Indeed the entries are of moderate growth and the determinant satisfies a first-order equation with at most a simple logarithmic pole, by the regular singular condition. Solving on the full basis therefore makes every $r_i$ vanish to order at least $B$ when the cutoff is large. Here a strict margin in the cutoff absorbs any logarithms.

Clearing denominators and using truncated inversion exactly as in \S\ref{s7.1} gives $P(\theta)z^a f\in\sum_{j\ge B}\C[\theta]z^j f$. Take $B=L$ and $a=-L,\ldots,-L+r-1$ for a state of consecutive predecessors. Each forward transfer row has denominator dividing a polynomial with root multiplicities at most $b$, by independence of the distant basis. 
\step{The other end.} For the reverse assertion work with $u=1/z$ and $\vartheta=u\,d/du=-\theta$. Use the full basis at $u=0$ under the hypothesis at infinity alone. Apply the same reduction to $u^a$ for $a=-L,-L-1,\ldots,-L-r+1$. Returning to $z$ gives, for $0\le i<r$,
\[
 P_i(-\theta)z^{L+i} f\in\sum_{j\ge L}\C[\theta]z^{-j}f ,
\]
with multiplicities at most $b_\infty$. These are identities of operators modulo the given equation over $\C(z)$. They can therefore be applied to the original series at zero, even though their construction used a different local basis. On coefficients, the left sides involve $f_{n-L-i}$ and the right sides use only $f_{n+j}$, $j\ge L$. The forward steps beyond $n+L$ are regular at the test point for large $L$. This gives the row bound for $T^{-1}$. No analytic continuation of a particular formal solution from one end to the other is required.

\step{Diagonals.} For a nonrational diagonal apply regular singularity and the local bound of Harder and Kramer-Miller \cite[\S2, Corollary 2.7]{hkm}. Explicitly, grade $d\ge1$ gives an algebraic diagonal in $d$ variables by \cite[Lemma 3.2]{hkm}, with local blocks of size at most $d$. For rational series all $p_x$ vanish in an exponential basis.\end{proof}

\begin{lemma}[A direct bound for complex factors]\label{tensorpole}
If $f$ of positive shift rank is a Hadamard product of $a$ algebraic series over $\C(z)$, then $p_x(f)\le a$ at every class.
\end{lemma}
\begin{proof}
A product of state coordinates can satisfy extra relations. To keep track of them, first take the abstract tensor product of the $a$ shift systems over $K$. No factor can have zero tail. The distant transfer is a tensor product, so its entries have pole order at most $a$ by the algebraic bound.

Multiplying the coordinate sequences gives a surjective linear map from this tensor space to their span in the ring of sequences. It commutes with the semilinear shift. The span of shifts of the specified product is a stable subspace of the image. To see why neither operation raises a pole order, choose a rational basis adapted first to the kernel and then to the inverse image of that subspace. At the two distant indices the basis matrices and their inverses are regular for sufficiently large $L$. The induced transfer is a diagonal block of the resulting block triangular matrix. Its entries satisfy the same bound.
\end{proof}

This direction of the inequality is useful when the minimal differential equation is unknown. Only the independence of the chosen \emph{shift} basis needs a proof.

\section{Three-term recurrences}\label{three}

\subsection{A uniform criterion for three-term recurrences}\label{s8.1}
Consider the recurrence
\[
 (n+1)^k a_{n+1}=P(n)a_n-R(n)a_{n-1},\quad
 M(n)=\frac1{(n+1)^k}
       \begin{pmatrix}P(n)&-R(n)\\(n+1)^k&0\end{pmatrix}.
\]
Assume $k\ge1$, $\deg P=\deg R=k$, with leading coefficients $A,C$ respectively, and that $A^2\ne4C$. Suppose the coefficients of $n^{k-1}$ in $P,R$ are $kA/2,0$. Assume $R$ has a zero of order $r\ge1$ at zero and no other integral zero. There is no integrality hypothesis on the solution.

\step{The width.} Only the two consecutive transitions at $-1,0$ matter for $w_0$. In $M(n)M(n-1)$ the bottom right entry is $-R(n-1)/n^k$, of order $-k$ at zero, and no entry has lower order. The determinant has order $r-k$. Hence
\[
                         w_0(M;\Z)=k+r .
\]
This also explains why removing a scalar factor cannot remove the obstruction.

\step{Excluding longer periods.} We show that a finite projective orbit forces a rational fixed section. By \S\ref{s6.3} each periodic section is rational. If there were at least three distinct periodic sections, take a common period $l$. A rational change of coordinates sends three of them to $0,1,\infty$. In these coordinates the $l$-step projective action fixes those constants, so the transfer is scalar. Transfers across arbitrarily long intervals of length divisible by $l$ would have width zero, a contradiction.

It remains to exclude a two-cycle. On rational sections the action is
$\alpha(n)\mapsto M(n-1)\cdot\alpha(n-1)$. At infinity its limiting transformation is induced by
\[
                       B=\begin{pmatrix}A&-C\\1&0\end{pmatrix}.
\]
It cannot exchange two distinct limits. A projectivity exchanging two points has trace zero in any lift, whereas $A\ne0$. If the limits agree, their common value is a fixed point. In a local coordinate the difference of the sections starts with $d n^{-j}$ for $d\ne0$, $j\ge1$. Translation preserves this coefficient. The projective map multiplies it by its limiting derivative, the ratio of the two eigenvalues of $B$ in one order. Exchange requires that ratio to be $-1$, again impossible.

This argument also covers a limiting eigenvalue ratio which is a root of unity of order greater than two. For example, in Zagier's case B the ratio has order six. An argument that assumes all nontrivial powers of the limiting map have the same two fixed points would miss this case.

\subsection{A degree obstruction to fixed sections}\label{s8.2}
Represent a rational fixed direction by a primitive polynomial column $v(n)=(u(n),w(n))^{\mathsf t}$ of degree $e=\max(\deg u,\deg w)$, meaning its two entries have no common factor. Write $B(n)=(n+1)^k M(n)$. There is an identity
\[
                    B(n)v(n)=g(n)v(n+1).
\]
Here $g$ is polynomial since $v(n+1)$ is primitive. Applying the adjugate and using primitivity of $v(n)$ shows $g\mid(n+1)^k R(n)$. The leading matrix $B$ of $B(n)$ is invertible, so $g$ has degree $k$. Write
\[
       v(n)=n^e(v_0+v_1/n+\cdots),\qquad
       g(n)=\lambda n^k(1+\gamma/n+\cdots).
\]
Leading terms give $Bv_0=\lambda v_0$. On comparing the next coefficients and pairing with a left eigenvector $\ell$ of $B$ one obtains
\[
 (e+\gamma)\lambda\,\ell v_0=\ell B_1v_0,\qquad
 B_1=\begin{pmatrix} kA/2&0\\ k&0\end{pmatrix}.
\]
Taking $v_0$ proportional to $(\lambda,1)^{\mathsf t}$ and $\ell=(1,-C/\lambda)$ gives
\[
                    e+\gamma=k/2 ,
\]
since $\lambda^2-A\lambda+C=0$ and the two eigenvalues are distinct. The coefficient $\gamma$ is minus the sum of the roots of $g$, with multiplicity.

\step{Three useful cases.}
For $k=3$ take $R=n(Cn^2+d)$ with $d=0$ or $-d/C$ equal to $1/9$ or $1/16$. Then $\gamma$ is an integer or an integer plus or minus $1/3$ or $1/4$. Neither possibility gives $e+\gamma=3/2$.

For $k=2$ take $R=Cn^2$. Write $g=\lambda n^j(n+1)^{2-j}$ with $0\le j\le2$. Then $\gamma=2-j$, so $e=j-1$. Yet the second row of the polynomial identity gives $n^j\mid u(n)$ and $u$ cannot vanish identically, by invertibility and that same row. Hence $e\ge j$, a contradiction.

For $k=1$ with $R=Cn$, the number $\gamma$ is integral, again impossible. This last case has width two. It will provide a sharpness example.

\begin{corollary}
Under the hypotheses of \S\ref{s8.1}, the quadratic and cubic cases above have no finite projective orbit and width greater than two. Every nonzero solution on a tail therefore has infinite Hadamard grade by \S\ref{s7.2}. The conclusion survives arbitrary nonzero rational-ratio twists.
\end{corollary}

\subsection{A family in every differential order}\label{s8.7}
Consider an equation
\[
 \begin{gathered}\left[\theta^k-zP(\theta)+Cz^2\prod_{i=1}^k(\theta+\alpha_i)\right]f=0,
 \\ P(n)=A n^k+B n^{k-1}+E n^{k-2}+\cdots,\qquad k\ge2 .\end{gathered}
\]
Take $AC\ne0$ and $0<\alpha_i<2$. Write $\rho_i=1-\alpha_i$, $S=\sum_i\max(\rho_i,0)$, and
$R(n)=C\prod_i(n-\rho_i)=C(n^k+r_1 n^{k-1}+r_2n^{k-2}+\cdots)$.
The coefficient recurrence is that of \S\ref{s8.1}. Its forward pole is $k$ and its width $k+\#\{i:\rho_i=0\}$, even when $R(0)\ne0$, by the same two-transition computation. Suppose the width exceeds two.

\begin{theorem}[Exponent test]
Every nonzero tail solution has infinite Hadamard grade if either of the following conditions holds.
\begin{itemize}\setlength{\itemsep}{1pt}
\item $A^2\ne4C,\ B=kA/2,\ r_1=0$ and $S<k/2$.
\item $A^2=4C$, and for $\lambda=A/2$ the polynomial
\[
     J(t)=t^2+(k-1-r_1)t+\binom{k}{2}+r_2-E/\lambda
\]
has no real root in $[-S,\infty)$.
\end{itemize}
The same infinite grade conclusion holds after every nonzero rational-ratio twist. The untwisted series, if a rational diagonal, has diagonal grade at least $k$.
\end{theorem}

\begin{proof}
By \S\ref{s8.1} positive width excludes three periodic directions and $A\ne0$ excludes a two-cycle, including at a double eigenvalue. For a fixed section use the primitive column and polynomial multiplier $g$ of \S\ref{s8.2}. The leading eigenvector has both entries nonzero, so its first entry $u$ has degree $e$. Let $j$ roots of $g$ be drawn from $R$, the others from the root $-1$ of $(n+1)^k$. The second row forces the full degree-$j$ part to divide $u$. Thus the scalar solution ratio has expansion
\[
 \frac{g(n)u(n+1)}{(n+1)^k u(n)}
 =\lambda(1+\beta/n+\delta/n^2+\cdots),\qquad
 \beta=e-j-\sum_{\text{chosen}}\rho_i\ge -S.
\]
For distinct eigenvalues the next coefficient gives $\beta=-k/2$, as in \S\ref{s8.2}. For a double eigenvalue insert this ratio into the recurrence divided by $n^ka_n$. The reciprocal of the preceding ratio has second coefficient $\beta^2-\beta-\delta$ after normalization. The coefficient of $1/n$ requires $B=\lambda(k+r_1)$, so failure of that equality itself excludes a section. At the next order division by $\lambda$ gives
\[
 \binom{k}{2}+k\beta+\delta+r_2-r_1\beta+\beta^2-\beta-\delta=E/\lambda .
\]
The $\delta$ terms cancel since $C=\lambda^2$. What remains is $J(\beta)=0$. Both cases give contradictions. Apply \S\ref{s7.2} and \S\ref{s7.3}.\end{proof}

For $A^2\ne4C$ and $B=kA/2$, every symmetric list of pairs $1\pm u$, $0\le u<1$, with optional extra ones, satisfies the first numerical bound. This includes all $R=Cn^k$ with the indicated leading coefficients and distinct characteristic roots.

\section{The fifteen sporadic sequences}\label{spor}

\subsection{Parameters and minimal diagonals}\label{s8.3}
The recurrences originating in Ap\'ery's irrationality proofs \cite{ap} occur here as D and $\gamma$. The six quadratic examples come from Zagier's search \cite{zag}. The cubic rows comprise the six examples of Almkvist and Zudilin \cite{az} and the three rows $s_7,s_{10},s_{18}$ grouped under Cooper \cite{coop,ms}. The names refer to the lists containing the examples.

Use \cite[Tables 1--2]{ms} with $a_0=1$, $a_1=b$ and the recurrence of \S\ref{s8.1}. The polynomials for the two families are
\[
\begin{array}{c|cc}
  k&P(n)&R(n)\\ \hline
  2&a n(n+1)+b&cn^2\\
  3&(2n+1)(a n(n+1)+b)& n(cn^2+d).
\end{array}
\]
Here $A=a$ in the quadratic case, $A=2a$ in the cubic case, and $C=c$ throughout. The width is at the integer class.
Table~\ref{sporadic} uses the forms from Gorodetsky \cite[Theorem 1.1 and Proposition 3.3]{goro}. Each row specifies a polynomial $U$ in $k$ variables. The series has coefficient $[x_1^n\cdots x_k^n]U^n$ and therefore equals
\[
                       \diag\frac1{1-tU(x_1,\ldots,x_k)} .
\]
For F we have divided all exponents of the original Laurent polynomial by two, which preserves constant terms of all powers. For the cubic cases put $e_1=x+y+z$, $e_2=xy+yz+zx$, $e_3=xyz$, $q=x^2+y^2+z^2$.

\begin{table}[htbp]
\caption{The fifteen sporadic sequences. Within each group the width $w$ is measured at the integers. The last column gives Gorodetsky's polynomials in the normalization $[x_1^n\cdots x_k^n]U^n=a_n$.}\label{sporadic}
\centering\footnotesize
\setlength{\tabcolsep}{3pt}\renewcommand{\arraystretch}{1.28}
\begin{tabular}{@{}lrrrrrrccl@{}}\toprule
Label&$k$&$a$&$b$&$c$&$d$&$w$&$\dg$&$\hg$&$U$\\
\midrule\multicolumn{10}{@{}l}{\emph{Zagier}}\\
A&2&7&2&$-8$&--&4&2&$\infty$&$(1+x)(1+y)(x+y)$\\
B&2&9&3&27&--&4&2&$\infty$&$3xy-x^3-y^3-1$\\
C&2&10&3&9&--&4&2&$\infty$&$(1+x+y)(xy+x+y)$\\
D&2&11&3&$-1$&--&4&2&$\infty$&$(1+x)(1+y)(1+x+y)$\\
E&2&12&4&32&--&4&2&$\infty$&$(x+y)^2-(xy-1)^2$\\
F&2&17&6&72&--&4&2&$\infty$&$-(x+y+1)(x^2+y^2-2xy-2x-2y+1)$\\
\midrule\multicolumn{10}{@{}l}{\emph{Almkvist--Zudilin}}\\
$\alpha$&3&10&4&64&0&6&3&$\infty$&$(1+e_1)(e_2+e_3)$\\
$\gamma$&3&17&5&1&0&6&3&$\infty$&$(y+z)(x+1)(1+x+y)e_1$\\
$\delta$&3&7&3&81&0&6&3&$\infty$&$(y-z+1)(-x+y+z)(x+z+1)(x+y-1)$\\
$\epsilon$&3&12&4&16&0&6&3&$\infty$&$(1+x)(1+y)(1+z)(1+e_1)$\\
$\eta$&3&11&5&125&0&6&3&$\infty$&$\prod_{\rm cyc}(zx+xy-yz-x-1)$\\
$\zeta$&3&9&3&$-27$&0&6&3&$\infty$&$e_1(e_1+e_2+e_3)$\\
\midrule\multicolumn{10}{@{}l}{\emph{Cooper}}\\
$s_7$&3&13&4&$-27$&3&4&3&$\infty$&$(x-1)(y+1)(x+z)(y-x-z+1)$\\
$s_{10}$&3&6&2&$-64$&4&4&3&$\infty$&$(1+x)(1+y)(1+z)(1+xyz)$\\
$s_{18}$&3&14&6&192&$-12$&4&3&$\infty$&$-(q-e_2-x+y-z)(q+xy+yz-zx+e_1)$\\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}[Proof of Theorem~\ref{mainD}] The recurrence gives the two lower bounds independently of the constant terms. In all rows $AC\ne0$, $A^2\ne4C$ and $R$ has no positive integer zero. The three nonzero values of $-d/c$ are $1/9,1/16,1/16$. Thus \S\ref{s8.2} gives infinite grade and implies that the two state coordinates are independent. In the two-step transfer of \S\ref{s8.1} the bottom right entry has pole order $k$ and no entry has a worse pole. Distant transitions leave that minimum order unchanged. Thus $p_0=k$ and \S\ref{s7.3} proves the lower bound. The diagonal formulas above attain these bounds.

The entries D and $\gamma$ are the Ap\'ery numbers for $\zeta(2)$ and $\zeta(3)$. The latter diagonal grade was obtained in \cite[Example 3.9]{hkm}. The first and fourteenth rows also occur in Theorem~\ref{mainG} as $F_3$ and $F_4$.

\subsection{Lucas congruences and strict inclusion}\label{s8.5}

The Lucas congruences of Malik and Straub \cite[Theorem 3.1]{ms} give, at every prime, with $f=\sum a_nz^n$,
\[
      \bar f=\left(\sum_{j=0}^{p-1}\bar a_jz^j\right)\bar f^p .
\]
Thus these fifteen integer D-finite series answer the reduction question of \cite{amf}. Each has positive radius by the constant term formula. Finite Hadamard products of algebraic series over any fixed number field are rational diagonals over that field by \cite[Lemma 3.2]{hkm}, using disjoint variables. The inclusion is strict over $\Q$. Even allowing complex algebraic factors cannot represent these fifteen witnesses. This removes both assumptions in \cite[Remark 4.2]{hkm}.\end{proof}

\step{General conversion.} The general algebraic-to-rational diagonal theorem of Denef and Lipshitz \cite{dl} permits extra variables. Here the constant term representation gives direct control of their number. For a Laurent polynomial $P$ choose $b\ge1$ making $U=(\prod x_i)^b P$ polynomial. Take the section retaining multiples of $b$ in each $x_i$ of $1/(1-tU)$, dividing the retained exponents by $b$. This is rational and regular by finite root averaging. Indeed, average over independent rotations of each variable, using the product of all rotated denominators as common denominator. It is a unit at zero. Invariance leaves only multiples of $b$ in each exponent, and conjugation preserves the result. Its diagonal is $\sum_n\CT(P^n)z^n$.

\section{Sharpness at width two}\label{sharp}

\subsection{Why Lucas congruences alone do not suffice}\label{s8.4}
All fifteen sequences in \S\ref{s8.3} satisfy the Lucas property \cite[Theorem 3.1]{ms}. Nevertheless, for all three Cooper sequences $a_{p-1}\equiv0\bmod p$ for every prime \cite[Lemma 2.2]{straub}. A proof needing a unit at the last index of every sufficiently long prime block would fail. The following example shows that Lucas congruences, nonalgebraicity and the absence of finite projective orbits together do not force infinite Hadamard grade.

\begin{proposition}[Boundary example]
Let $D_n=[z^n](1-6z+z^2)^{-1/2}$ be the central Delannoy numbers and put $b_n=\binom{2n}n D_n$. Then $b_n$ is a non-hypergeometric integer sequence with Lucas congruences at every prime. Its minimal recurrence has order two, no finite projective orbit and width two at the integers. Its generating function has Hadamard grade exactly two.
\end{proposition}

\begin{proof}
The identity
\[
 \sum_{n\ge0}D_nz^n
    =\operatorname{CT}_x\frac{1}{1-z(3+x+2/x)}
    =\frac1{\sqrt{(1-3z)^2-8z^2}}
\]
follows by binomial expansion. Thus $D_n$ is a positive integer. Differentiating the last expression gives
$(n+1)D_{n+1}=3(2n+1)D_n-nD_{n-1}$. This is the linear case of \S\ref{s8.2} with $A=6,C=1$. Its projective action has no finite orbit. Multiplication by the central binomial coefficients is a scalar twist up to rational change of basis. Concretely,
\[
       (n+1)^2 b_{n+1}=6(2n+1)^2 b_n-4(4n^2-1)b_{n-1}.
\]
The system retains its width and orbit properties. No first-order recurrence can hold even on a progression, by the independence in \S\ref{s6.3}. Multiplying the recurrence by $z^{n+1}$ and summing gives a polynomial differential equation linear in the series and its derivatives, hence D-finiteness.

Both factors are constant terms of powers of integral Laurent polynomials supported on $[-1,1]$, using $2+x+1/x$ for the central binomial coefficients. In $P(x)^{pn+j}\equiv P(x^p)^nP(x)^j\bmod p$, $0\le j<p$, the only exponent divisible by $p$ in the second factor is zero. Taking constant terms gives Lucas congruences for each factor and their product.

Finally the two generating functions are algebraic. To exclude grade one, put $\lambda=3+2\sqrt2$. Factoring $1-6z+z^2=(1-\lambda z)(1-\lambda^{-1}z)$ gives
\[
 b_n\sim\frac{(4\lambda)^n}{\pi n\sqrt{1-\lambda^{-2}}}.
\]
Indeed convolve the binomial expansions and use $\binom{2n}n/4^n\sim1/\sqrt{\pi n}$. Terms with second index $j>n/2$ are exponentially small after scaling, and the rest are dominated by a summable geometric bound. At $z=t/(4\lambda)$ the series therefore grows like a positive constant times $-\log(1-t)$ as $t\uparrow1$, by comparison of tails. A Puiseux expansion cannot have that growth. This proves the claim.\end{proof}

\subsection{Every finite grade at width two}\label{s17.2}
\begin{theorem}[Paired families]
Let $D_n$ be the central Delannoy number of \S\ref{s8.4}. For every $d\ge1$ the series
\[
               E_d(z)=\sum_{n\ge0} D_n\binom{2n}{n}^{d-1}z^n
                  \quad\text{has}\quad(\dg,\hg)=(d,d).
\]
It has minimal shift rank two and width two at the integers. For $d\ge2$ the Franel series $F_{d+1}$ has pair $(d,\infty)$. These pairs persist on every arithmetic progression of positive step.
\end{theorem}

\begin{proof}
Two different coefficient fields enter the two minima. We obtain a lower bound for each minimum from the same integer pole. By \S\ref{s8.1}--\S\ref{s8.2} and \S\ref{s8.4}, the Delannoy system has no periodic direction, width two and $p_0=1$. The central binomial ratio $4(n+1/2)/(n+1)$ has signed order $-1$ at the integers. Each copy therefore raises $p_0$ by one without changing the width or the projective action. The observation remains cyclic and of rank two. Thus $p_0(E_d)=d$. The transfer theorem bounds the rational diagonal grade from below by $d$, and Lemma~\ref{tensorpole} gives the same lower bound for Hadamard grade even over $\C$.

The $d$ algebraic factors in the definition of $E_d$ attain the latter bound. For the former, multiply the Delannoy symbol of \S\ref{s8.4} by $d-1$ copies of $2+x+x^{-1}$ in separate variables. The construction of \S\ref{s8.5} gives a rational diagonal over $\Q$ in $d+1$ variables. This avoids any descent assertion for factorizations with complex coefficients. Theorem~\ref{mainG} gives the Franel pair.

On a section $mj+r$ the projective hypothesis persists since a period there would give a period for the original system after the affine change of variable. The distant transfer at zero retains its two extreme orders and the same elementary divisors. The observation stays cyclic, so both lower bounds persist. For the upper bounds section each algebraic factor of $E_d$. For either rational diagonal select the exponents congruent to $r$ modulo $m$ in each variable and replace each exponent $mj+r$ by $j$. This is rational by the finite rotation sum, division by the selected monomial and invariance under independent rotations. Regularity at the origin follows by using the product of the rotated denominators, a unit there. The rational expression descends to $\Q$ by conjugation. This proves the assertion.\end{proof}

\step{Two families of order two.} Put $B_n=\binom{2n}{n}$ and $A_n=[z^n]F_3$. Row A of Table~\ref{sporadic} gives $p_0=2$ and width four for $A_n$. As above, $A_n B_n^{d-2}$ has $p_0=d$ and still has width four. Its shift rank stays two because the scalar twist is invertible on a tail and preserves independence of consecutive shifts. The width criterion gives infinite Hadamard grade. For the diagonal upper bound multiply the two-variable Laurent symbol from row A by $d-2$ copies of $2+x+x^{-1}$ in fresh variables. The resulting $d$ variables give diagonal grade at most $d$, matching the transfer bound. Lucas congruences hold for both twisted families by multiplication, using Sections~\ref{s8.5} and \ref{s8.4}. Thus the comparison at order two uses a fixed power $s=3$ throughout.

\step{A consequence for rational twisting.} Even among integer sequences with the Lucas property at every prime and no finite projective orbit, recurrence order two supports arbitrarily large finite Hadamard grades. Their integer width is always two. In contrast, the examples of \S\ref{s8.3} remain of infinite Hadamard grade after division by any of the binomial twists. The proof uses only the width and the projective hypothesis for this last conclusion.

\section{Two catalogues of differential equations}\label{catalogues}

\subsection{Zagier's complete search table}\label{s8.6}
Use Zagier's parameters $(A,B,\lambda)$ \cite{zag} in
\[
 (n+1)^2u_{n+1}=(An(n+1)+\lambda)u_n-Bn^2u_{n-1},\qquad u_0=1,\ u_1=\lambda .
\]
The first column refers to his numbered table. The counts are for that finite search. No classification of integral triples outside it is assumed.

\begin{center}\small\renewcommand{\arraystretch}{1.21}
\begin{tabular}{llrcc}
\toprule
Indices & Family & Count & $\dg$ & $\hg$\\ \midrule
1, 4, 12, 18, 23, 28, 30, 32 & Terminating & 8 &0 &1\\
3, 6, 15, 21, 24, 29, 31, 33 & Polynomial in $n$ & 8 &0 &1\\
11, 14, 16, 17, 20, 22, 27, 34--36 & Hypergeometric &10 &2 &2\\
2 & Even subsequence G &1 &2 &2\\
19, 25, 26 & Legendrian &3 &2 &$\infty$\\
5, 7, 8, 9, 10, 13 & Sporadic A--F &6 &2 &$\infty$\\
\bottomrule
\end{tabular}
\end{center}

\begin{proof}[Verification of the table] We separate the changes of variable that preserve algebraicity from those for which we need the width test. \step{Hypergeometric and rational cases.} Write $G_t(z)=\sum (t)_n(1-t)_nz^n/(n!)^2$. For $B=0$ take $t(1-t)=\lambda/A$, giving $G_t(Az)$. The ten nonterminating cases have rational nonintegral $t$. The binomial factors exhibit grade two and the integer class forces it by \S\ref{s1}. The Hadamard product of two algebraic series is a three-variable diagonal \cite{hkm}. Two variables would give an algebraic series. For integral $t$ one upper parameter is a nonpositive integer. The series then terminates. Entry 11 has coefficients $\binom{2n}{n}^2$. Entry 2 is its substitution $z\mapsto z^2$ by the recurrence. Zero insertion preserves the grade by \S\ref{s1}, and squaring every variable in a rational representative gives the claimed diagonal.

\step{The entire Legendrian family.} Put $A=2D,\ B=D^2,\ \lambda=D(1-t(1-t))$, $D\ne0$. The series is
\[
                  \frac1{1-Dz}\,G_t\!\left(\frac{-Dz}{1-Dz}\right).
\]
Indeed its coefficients are $D^n\sum_j(-1)^j\binom nj(t)_j(1-t)_j/(j!)^2$, by expansion. Substitution in the Gauss equation gives the displayed recurrence. For integral $t$ the displayed binomial sum has a bounded range of nonzero $j$. Its coefficients are therefore $D^n$ times a polynomial in $n$, and $D=1$ in the eight polynomial entries. For rational nonintegral $t$ and rational $D$ it has diagonal grade at most two. In a three-variable representative replace $X$ by $-DX/(1-DXYZ)$ and multiply by $1/(1-DXYZ)$.

For the lower bound normalize $D=1$. The width is four. The three-direction and two-cycle arguments in \S\ref{s8.1} still work, since the repeated limiting eigenvalue has ratio $1$. In \S\ref{s8.2} one has $g=n^j(n+1)^{2-j}$ and $n^j\mid u(n)$. A fixed direction would thus supply a nonzero polynomial solution by multiplying its column by $n^{-j}$. Comparing leading terms for degree $e$ gives $\lambda=1+e(e+1)$, impossible for nonintegral $t$. Apply \S\ref{s7.2}. The three entries have $t=1/2,1/3,-1/2$ respectively. The remaining six entries are in \S\ref{s8.3}.\end{proof}

\subsection{The degree-two Calabi--Yau catalogue}\label{s8.8}
We use the numbering $2.j$ of Almkvist and van Straten \cite[Appendices A--C]{avs}. Take the normalized holomorphic solution at zero of each operator. The entries tagged xx or yy are alternative presentations and are excluded from the count. Degree two refers to the variable $z$ in the operator. For precision the sample is $2.1$ through $2.69$, inclusive. It includes the reducible $2.66$ because we are testing the normalized solution, and excludes the separately numbered $2.70$. This convention matters when comparing counts with the list of essentially distinct operators.

\begin{theorem}[Catalogue theorem]
The 68 entries other than $2.66$ have infinite Hadamard grade. The reducible entry $2.66$ has grade pair $(2,2)$. For $2.1$--$2.38$ and $2.52$--$2.57$ the pair is $(4,\infty)$. For the other 24 entries the argument gives $\dg\ge4$ whenever a rational diagonal exists.
\end{theorem}

\begin{proof}
The product cases inherit a projective obstruction from a lower order system. For the remaining cases we will inspect the exponents of the operator. \step{Products.} The first 38 entries are the products in \cite[Appendix A]{avs} of one of the four hypergeometric sequences $H_t$ with a sporadic quadratic or a nonintegral Legendrian sequence. Here $H_t$ has generating series $G_t(D_t z)$, with
\[
             (t,D_t)=(1/2,16),(1/3,27),(1/4,64),(1/6,432).
\]
The family names $a,b,c,d,f,g$ in \cite{avs} correspond in order to A, D, C, E, B, F in \S\ref{s8.3}. The other four $e,h,i,j$ are the normalized transforms of \S\ref{s8.6}. The products involving them are taken in the specific variable of the table. Equivalence by a nonlinear coordinate change need not preserve Hadamard grade.

Entries $2.52$--$2.57$ are central binomial twists of the six cubic Almkvist--Zudilin cases. Thus all 44 claims about Hadamard grade follow from twist invariance of the obstruction in \S\ref{s7.2}. The forward pole order increases from two by two, or from three by one, by counting the lower integer parameters of the twist. Hence $\dg\ge4$.

For the upper bound each $H_t$ is the constant term of powers in two variables. For halves use $(2+x+1/x)(2+y+1/y)$. For the other three take
\[
            \frac{(1+x+y)^b}{x^u y^v},\qquad
              (b,u,v)=(3,1,1),(4,2,1),(6,3,2).
\]
The multinomial coefficients verify the formulas by successive ratios. The Legendrian transform replaces a Laurent polynomial $P$ for $H_t$ by $D_t-P$, up to rescaling. The central binomial factor uses one variable. Multiply the Laurent polynomials on disjoint sets of variables and apply \S\ref{s8.5}.

\step{The exception.} Entry $2.66$ is the operator square of $\theta^2-12z(6\theta+1)(6\theta+5)$. Its normalized solution is $G_{1/6}(432z)$, by uniqueness from the recurrence. This explains both finite grades and the importance of taking a minimal shift basis.

\subsection{Checking the other 24 operators}\label{s8.9}
All parameters in this subsection refer to the notation of \S\ref{s8.7} with $k=4$. The following data suffice to check the conclusion by hand. They also specify how to interpret the catalogue in case of typographical discrepancies. We use the factored operators or the indicated Hadamard products in \cite{avs} and the exponents of the tilde operators in its monodromy table. For $2.48$ take $23/24$ from the row $\widetilde{11}$ of the monodromy table. For $2.64$ and $2.65$ the leading coefficients of the factored $z^2$ terms are $12\cdot6^2=432$ and $48\cdot2^2\cdot4^2=3072$. For $2.69$ use the coefficient row $(59,118,105,46,8)$ in descending powers of $\theta$. These choices specify the operators even where two displays in \cite{avs} differ.

\step{Distinct characteristic roots.} The pairs $(A,C)$ for the six indices below have $A^2\ne4C$. In each case $B=2A$, and the $\rho_i$ are two opposite pairs with absolute values $u,v$.
\begin{center}\small
\begin{tabular}{rrrrrrr}
\toprule
$j$ in $2.j$ &60&61&62&64&65&69\\\midrule
$A$&48&104&65&43&112&59\\
$C$&$-1024$&$-432$&64&432&3072&864\\
$u$&$1/2$&$1/2$&$1/4$&$1/6$&$1/2$&$1/3$\\
$v$&$1/4$&$1/3$&0&0&$1/4$&0\\
\bottomrule
\end{tabular}
\end{center}
Here $S=u+v<2$, so the first test applies.

\step{Repeated roots.} Each remaining entry has $4C=A^2$. For $j=39,\ldots,51$, $J(t)=(t+1/2)(t+5/2)$, since $r_1=0$ and $2E/A-r_2=19/4$. In order, the numbers $S$ are
\[
  3/10,\ 2/5,\ 1/6,\ 1/6,\ 1/4,\ 3/8,\ 1/3,\ 5/12,\
      1/4,\ 1/4,\ 1/3,\ 1/3,\ 1/3 .
\]
Every one is less than $1/2$. For the last five entries the check reads
\begin{center}\small\renewcommand{\arraystretch}{1.16}
\begin{tabular}{rrrrrrr}
\toprule
$j$&$A$&$E$&$S$&$3-r_1$&$J(0)$&$J(-S)$\\\midrule
58&216&390&$1/2$&3&$77/36$&$8/9$\\
59&3456&6816&$1/2$&3&$65/36$&$5/9$\\
63&128&252&$1/4$&3&2&$21/16$\\
67&216&366&$2/3$&$10/3$&$91/36$&$3/4$\\
68&512&788&$7/8$&$7/2$&$45/16$&$33/64$\\
\bottomrule
\end{tabular}
\end{center}
Thus $J(-S)>0$ and $J'(-S)>0$ throughout. This proves the second test, including the two nonsymmetric Bogner cases. The coefficient $C$ is nonzero and the $\alpha_i$ lie in $(0,2)$ in all cases. The initial vector is nonzero and the companion matrices are invertible from $n=1$ onward. This completes the catalogue proof.\end{proof}

The lower bound on diagonal grade uses the forward pole of order four. It alone supplies no rational representative for the last 24 operators. The statement is restricted to the numbered degree-two list and to its given coordinates.

\section{Projective tests in arbitrary rank}\label{projective}

\subsection{One moving hyperplane in any rank}\label{s11.1}
Let $\sigma$ act on $K=\C(n)$ by $n\mapsto n+1$. Consider $\sigma X=M(n)X$ of rank $r\ge2$, with $M\in\GL_r(K)$, and write $M_j=\sigma^{j-1}M\cdots M$. A subvariety $Z$ of $\PP^{r-1}_{\bK}$ is periodic if $\sigma^j Z=M_j Z$ for some $j\ge1$. The extension of $\sigma$ to $\bK$ is fixed. The same terminology applies to linear subspaces of the state space.

\begin{theorem}[Projective criterion]
Suppose there is no proper nonempty periodic projective subvariety. For every nonzero tail solution and every nonzero rational linear observation $a_n=\ell(n)X_n$, finite Hadamard grade forces
\[
                             p_x+q_x\le2\quad\text{for every }x.
\]
This conclusion persists under nonzero rational-ratio twists. A single violation gives infinite grade.
\end{theorem}

\begin{proof}
Use the sequence components of \S\ref{s6.1}, adjoining all entries of $X$ and the proposed factors. A component has $X\ne0$, since invertibility prevents a zero state on the tail. The homogeneous equations of its projective point over $K$ define an invariant projective locus for the component step. After extension to $\bK$ this locus is still nonempty and periodic. It must be the whole space. In particular the ratios $X_i/X_1$ for $i>1$ are algebraically independent and every nonzero linear observation is nonzero in every component. This also holds on every progression, by refining the component step.

Put $F=K(X_i/X_1:i>1)$. Its relative algebraic closure $L$ in the component field $E$ is finite over $F$. As in \S\ref{s6.2}, $K$ is relatively algebraically closed in $E$, so extending constants to $k=\bK$ gives a field $Lk$ of unchanged degree. Normalize $\PP^{r-1}_k$ in $Lk$. The result is a connected finite cover. Its non-\'etale locus has closed image, which is proper by generic separability. The component shift lifts to the normalization by functoriality and carries this image into its translate. Thus the image is empty by the hypothesis.

There is no nontrivial connected finite \'etale cover of projective space in characteristic zero. Here one can identify $k$ abstractly with $\C$ by transcendence bases, then use the simply connected complex projective space and the analytic covering associated to a finite \'etale map. Hence the degree is one and $F$ is relatively algebraically closed in $E$.

\step{The divisor.} For a suitable multiple of the component step write $\rho=\sigma^m$ and let $H$ be the hyperplane $\ell X=0$. Then $\rho a/a\in F$ and
\[
                    \operatorname{div}(\rho a/a)=\rho[H]-[H].
\]
Its two terms are distinct because $H$ has infinite orbit.

\subsection{From invariant equations to a projector}\label{s11.2}
The Segre argument of \S\ref{s6.2} applies over $F$. All iterated factor ratios have bounded pole divisor on projective space by taking a common denominator for a finite $K$-basis. Zero divisors have bounded total degree, since a principal divisor has degree zero. Formula \eqref{e11} holds on prime hypersurfaces. The orbit summation, vanishing on finite orbits after a power, and nonnegativity of primitives are unchanged. Their sum is the single prime divisor $[H]$, so all but one ratio have zero divisor. A rational function with zero divisor on projective space belongs to $K^\times$.

On a progression all but one factor therefore combine into a rational-ratio sequence. The remaining factor is algebraic. Every observation is cyclic over every step. Indeed the span of its iterated covectors is stable and its annihilator would otherwise be a proper nonzero periodic subspace. Coordinate independence on a progression follows from the component argument. Dividing by the rational-ratio factor and passing to a cyclic basis preserve the width, exactly as in \S\ref{s7.2}. The algebraic bound in \S\ref{s7.3} proves the projective criterion.\end{proof}

\step{A smaller test.} The apparent cost is to exclude invariant equations of all degrees. We reduce this to linear subspaces and one endomorphism of rank one. Assume henceforth no proper nonzero \emph{linear} subspace is periodic.

Were a projective subvariety periodic, its homogeneous ideal in some positive degree $d$ would give a nonzero proper subspace $W(n)$ of forms. For the natural action $g\cdot f=f\circ g^{-1}$ we have
\[
                   W(n+l)=M_l(n)\cdot W(n).
\]
The space is defined over $K$. Indeed its Grassmann coordinates generate a finite extension preserved by $\sigma^l$ and its inverse, hence trivial by the affine-line argument of \S\ref{s6.1}. This argument works also for periodic linear spaces. Let $\mathfrak h(n)$ denote the Lie algebra of endomorphisms whose infinitesimal action preserves $W(n)$. It is transported by conjugation.

\begin{lemma}[Projector lemma]
If $\mathfrak h$ contains a rank-one endomorphism of nonzero trace over $\bK$, then $W$ cannot be proper and nonzero.
\end{lemma}

\begin{proof}
Scale the endomorphism to a projector. Form the unital associative algebra $A$ over $\bK$ generated by all such projectors in $\mathfrak h$. Its set of generators is stable under the semilinear transport of step $l$. The common kernel of the projectors is invariant and proper, hence zero. The sum of all simple $A$-submodules of $\bK^r$ is invariant and nonzero, hence the whole space. Choose a direct sum decomposition into simple submodules by successively adding a simple submodule outside the previous sum.

\subsection{Two ways to find a projector}\label{s11.3}
Each simple submodule has nonzero image under some projector. That image is a line and lies in one summand of the chosen decomposition, since the projector preserves all summands and has rank one. The simple submodule therefore meets that summand and equals it. The finite set of all simple submodules is permuted by transport. Periodicity excludes more than one summand, so $A$ acts irreducibly.

For a generating projector $P$ and $Y\in\mathfrak h$, both $PY$ and $YP$ belong to $\mathfrak h$, since $PYP$ is a scalar multiple of $P$ and
\[
             [P,[P,Y]]=PY+YP-2PYP.
\]
In particular $APA\subset\mathfrak h$ in the sense of linear spans. For $P=v\otimes\phi$ the spaces $Av$ and $\phi A$ fill the state space and its dual by irreducibility. Hence $\mathfrak h=\End(\bK^r)$. No proper nonzero subspace of forms of fixed degree is stable under this Lie algebra. Diagonal operators separate monomials, and the operators $x_i\partial_{x_j}$ connect them all in characteristic zero. This proves the lemma.\end{proof}

\step{Test at infinity.} Suppose a rational basis makes the step matrix regular and invertible at infinity, with eigenvalues $\lambda_i$ there of pairwise distinct absolute values. Suppose for some index $i$ there is an additive homomorphism on the multiplicative group they generate, zero on all $\lambda_j$ except $\lambda_i$, where it is nonzero. Then no proper nonempty periodic projective subvariety exists.

Indeed, over $\C((1/n))$ the system diagonalizes formally. Diagonalize the constant term and kill successive off-diagonal entries by gauges $I+n^{-a}H$, $a=1,2,\ldots$. Translation does not change the coefficient at order $a$ of the gauge, so the divisors in the off-diagonal equations are the nonzero eigenvalue differences. In this basis each monomial in the space of forms is a weight vector with limiting multiplier $\prod_j\lambda_j^{-u_j}$ for exponent vector $u$.

For a transported subspace, take its Pl\"ucker coordinates in this monomial basis. The ratio of any two nonzero coordinates is a Laurent series. Its translate divided by itself has leading value one. Consequently the two products of limiting weights, raised to the period $l$, agree. Applying the homomorphism shows that the sums of the $i$th exponents coincide. Scaling the $i$th state coordinate thus stabilizes the Pl\"ucker line and hence the subspace. Its derivative is a rank-one projector in the formal stabilizer. Existence of a trace-one rank-one matrix is a polynomial condition, so a solution exists over $\bK$ by the Nullstellensatz.

The same formal argument on the state space shows that \emph{one-step} linear irreducibility suffices here. Two coordinate bases differing in one index cannot both support nonzero minors because the absolute values differ. Any two bases are connected by single exchanges. Thus a periodic subspace is a coordinate plane formally, hence already stable under one step.

\subsection{A single simple pole}\label{s11.4}
Here is a second way of producing the projector. It works for either direction of translation. Assume as before that no proper nonzero linear subspace is periodic.

\begin{lemma}[Finite-point test]
Suppose that across some translate class a sufficiently long transfer has a simple pole of rank one in its leading coefficient, and its inverse is regular. Then no proper nonempty projective subvariety is periodic.
\end{lemma}

\begin{proof}
Suppose a space $W(n)$ of equations as in \S\ref{s11.2} exists. Its rational curve in the Grassmannian is generically in a single $\GL_r$-orbit. Indeed, from a starting value avoiding all translates of the finitely many exceptional points, the values at all integer multiples of $l$ from it lie in one orbit. This infinite subset of the parameter line is Zariski dense. An algebraic group orbit is locally closed, so its preimage contains an open subset. For clarity, the orbit contains an open part of its closure by constructibility of the orbit map, and its translates cover the orbit.

It follows that there is a rational matrix $C(n)$ whose infinitesimal action on $W(n)$ gives $W'(n)$ as a tangent vector. Over $\C$ the orbit map has surjective differential onto the tangent of the orbit, as follows from constant rank under translation and smoothness in characteristic zero. Solving the resulting linear system at the generic point gives the claimed rational matrix.

Take a transfer $U(n)$ from $n-L$ to $n+L$ with $L$ a sufficiently large multiple of $l$, and expand in $t=n-c$ in the specified class. The two endpoints avoid the exceptional sets for $W,C$. Differentiating $W(n+L)=U(n)\cdot W(n-L)$ shows that
\[
             U'U^{-1}+U C(n-L)U^{-1}-C(n+L)
                        \ \in\ \mathfrak h(n+L).
\]
In local regular invertible bases $U=E\,\operatorname{diag}(t^{-1},1,\ldots,1)F$ by elementary divisors. The expression has at most a simple pole. In the $E$ basis the polar coefficient of the first term is $-\operatorname{diag}(1,0,\ldots,0)$ plus a matrix supported on the rest of the first row. The second contributes only on the rest of that row, and the third is regular. The residue has rank one and trace $-1$.

\step{Specialization at the endpoint.} Write $a=c+L$ and choose an affine Grassmann chart containing the generic $W$. On this chart choose rational matrices $J(x)$ and $D(x)$ whose columns and kernel respectively describe $W(x)$ in the space of forms. Thus $\operatorname{im}J(x)=W(x)=\ker D(x)$. After removing finitely many values these matrices are regular and have constant ranks. Write $d\pi$ for the infinitesimal action on forms. The stabilizer equations in this chart are simply
\[
               D(x)\, d\pi(H)\,J(x)=0.
\]
Take $x=a+t$ and let $H(t)$ be the displayed logarithmic derivative with both endpoint corrections. Multiply the equations by $t$ before setting $t=0$. We obtain $D(a)d\pi(H_{-1})J(a)=0$. Passing back from the $E$ basis conjugates the residue by $E(0)$, preserving rank and trace.

\step{Returning to the generic point.} Only finitely many $L$ are excluded by the chart and endpoint poles. Extending a sufficiently long transfer preserves the elementary orders, so the preceding calculation works for infinitely many distinct $a$. In the chart impose the stabilizer equations, all two-by-two minors of $H$ equal to zero and $\tr H=-1$. If these equations had no solution over $\overline{\C(x)}$, the Nullstellensatz would express $1$ in their ideal over $\C(x)$ (membership descends by linear algebra). Clearing denominators would exclude solutions outside finitely many $a$. This contradicts the residues just obtained. The generic solution has rank one because of the trace. The projector lemma gives the contradiction.\end{proof}

This use of the derivative requires the two endpoint terms. The logarithmic derivative of the transfer alone need not preserve the equations when their coefficients vary with $n$.

\section{Franel sums}\label{moments}

\subsection{A moment system for every Franel power}\label{s12.1}
\begin{theorem}[The moment system]
For $s\ge3$ the series $F_s$ has grade pair $(s-1,\infty)$. Every nonzero solution of the moment system below has infinite Hadamard grade in every nonzero rational observation, even after any nonzero rational-ratio twist.
\end{theorem}

\begin{proof}
We construct the shift system, establish that its rank cannot drop, and test the projective action separately for the two parities. Put $m=\lfloor(s+1)/2\rfloor$ and use the $m$ entries
\[
       X_{n,i}=\sum_{k=0}^n\binom nk^s(k-n/2)^{2i},\qquad 0\le i<m.
\]
We will prove that this state is minimal, compute a forward pole at the integer class, and exclude every periodic projective locus. The moment lower bound and the shifted congruence in \S\ref{s12.3}--\S\ref{s12.4} are adaptations of Nguyen-Dang \cite{nd}, using the deformation of Straub and Zudilin \cite{sz}. We give the details to make the subsequent use of the full system independent of the status of that preprint.

\step{Two polynomial bases.} Write $h=n/2$, $x=k-h$, and $\operatorname{ev} f=(f(x)+f(-x))/2$. Define
\[
      \mathcal L_n f=\operatorname{ev}\big((h-x)^s f(x+1/2)\big),
        \qquad \deg f<2m .
\]
The target consists of even polynomials in $x$ of degree at most $4m-2$. Both dimensions are $2m$. The map is invertible for $n\ne0$. If its value is zero, the unsymmetrized product is odd and divisible by both $(h-x)^s$ and $(h+x)^s$. This forces $f=0$ by degree for even $s$. For odd $s$ the only additional possibility is a constant multiple of $(h^2-x^2)^s$, which is even.

Set $L_j=\mathcal L_n(u^j)$, where $u$ is the argument of $f$. For odd $j=1,3,\ldots,2m-1$, the leading degree is $2m+j-1$ with coefficient $-1$ if $s$ is odd, and $(j-sn)/2$ if $s$ is even. Thus the $L_j$ for odd $j$ complement the low even monomials $1,x^2,\ldots,x^{2m-2}$ over $K$.

\step{Backward shift.} Summing $L_j$ against $\binom nk^s$ gives zero for odd $j$, by the change from $n$ to $n-1$ and reflection. For even $j=2i$ it gives $n^s X_{n-1,i}$. Reduce each $L_{2i}$ modulo the odd columns to the low even basis, and divide the resulting row by $n^s$. The matrix $B(n)$ of these rows satisfies
\[
                              X_{n-1}=B(n)X_n .
\]
Both polynomial bases are invertible over $K$, so $B$ is invertible. The first coordinate is the Franel sequence.

\subsection{The singularities of the moment system}\label{s12.2}
The determinant of $\mathcal L_n$ is proportional to $n^{2ms-m(2m-1)}$. First replace $(x+1/2)^j$ by $x^j$, a triangular change of determinant one. Then scale $x$ by $n$ and sum the column degrees $s+j$ minus the even row degrees. Dividing by the high odd block and normalizing the low columns gives, up to nonzero constants,
\[
 \det B(n)\ \sim\
  \begin{cases}
     1 & s=2m-1,\\
     n^m/\prod_{j=1,3,\ldots,2m-1}(j-sn)&s=2m .
  \end{cases}
\]
Here $\sim$ means equality up to a constant. There are no other possible poles in the reduction. At every nonintegral point $j/s$ in the even case exactly one diagonal entry of the triangular high block vanishes simply. Its inverse has at most a simple pole with rank-one residue, by the adjugate formula. The determinant forces that pole to survive in $B$. The inverse of $B$ is regular there by the same minor argument. These points are distinct modulo integers.

\step{An entry of the inverse.} To express the low polynomial $1$ in the full basis solve $\mathcal L_n f=1$. Then
\[
        (h-x)^sf(x+1/2)\equiv 2\pmod{(x+h)^s}.
\]
The degree of $f$ is at most $s-1$. For odd $s$ this follows from the coefficient of $x^{2s}$ in $\mathcal L_n f$. With $u=x+1/2$, Taylor inversion gives
\[
     f(u)=2\sum_{j=0}^{s-1}\binom{s+j-1}{j} n^{-s-j}
                                          (u-1/2+n/2)^j .
\]
The even coefficients of $n^sf(u)$ are exactly the first row of $B^{-1}$, since the odd columns vanish on reduction. The coefficient of $u^0$ has pole order $s-1$ at zero. All other integral transitions are regular and invertible. Thus $p_0\ge s-1$ once minimality is established.

For odd $s$ the coefficient of $x^{s-1}$ in $L_0/n^s$ has order $1-s$ and needs no reduction. For even $s$, the determinant gives $\nu_0(B)\le1$. Consequently the width is at least $2s-2$ for odd $s$ and at least $s-2$ for even $s$. These exceed two except possibly at $s=4$, already covered by $s_{10}$ in \S\ref{s8.3}. Directly at $s=4$ reduction gives $B_{0,1}=5/(n(4n-1))$, which suffices as well.

The determinant and the inverse calculation serve different purposes. The forward pole controls diagonal grade. The width tests whether a scalar factor could remove that pole without introducing a large pole in the opposite direction.

\subsection{The characteristic roots from a real torus}\label{s12.3}
We follow Nguyen-Dang \cite[\S\S2--3]{nd} for the lower bound on recurrence order. The moment description will serve two purposes, giving a diagonal and identifying enough singular values to certify minimality. Put $d=s-1$ and take
\[
 P=\left(\prod_{i=1}^d(1+z_i)\right)\left(1+1/\prod_{i=1}^d z_i\right).
\] On $z_i=e^{i t_i}$ the function is real and equals
\[
  2^s\cos\left(\tfrac12\sum_i t_i\right)\prod_i\cos(t_i/2).
\]
Its $n$th moment for normalized Haar measure is $\CT(P^n)=X_{n,0}$ by binomial expansion. Thus \S\ref{s8.5} gives $\dg(F_s)\le s-1$.

\step{Distinct critical values.} Off the zero set, differentiation of $\log|P|$ forces the angles to agree modulo $2\pi$ with $st_i=0\bmod 2\pi$. The nonzero critical values are
\[
             \lambda_j=(-1)^j(2\cos(\pi j/s))^s,
             \qquad 0\le j<s/2.
\]
They have distinct absolute values. At the corresponding points the Hessian of $\log|P|$ is $-\frac14\sec^2(\pi j/s)(I+\mathbf1\mathbf1^{\mathsf t})$. All points over a given nonzero critical value are extrema of the same kind among the critical points. By the Morse lemma and polar coordinates their contributions to the pushforward density near that value have the form $\mathbf1_{v>0}v^{d/2-1}h(v)$ on the same side, with $h$ smooth and $h(0)>0$. Regular points give smooth contributions. Thus the pushforward measure $\mu$ fails to be smooth at all $m$ values \cite[\S\S2--3]{nd}.

\step{A lower bound on shift rank.} Suppose $\sum_{j=0}^l p_j(n)X_{n+j,0}=0$ for $n\ge N$. Put $D=\max\deg p_j$, $\chi(x)=\sum_j [n^D]p_j\,x^j$ and $E=x\,d/dx$. The compactly supported distribution
\[
                        x^N\sum_j p_j(-E-1)(x^j\mu)
\]
has all moments zero by transposition. Its entire Fourier transform therefore vanishes. Off zero and the roots of $\chi$ the resulting differential equation has nonzero highest coefficient $(-x)^D\chi(x)$. A distributional solution is smooth there, by reduction to a first-order system and multiplication by an inverse fundamental matrix. Thus $\chi$ vanishes at each $\lambda_j$, so $l\ge m$. The moment system gives equality. The coordinates of $X$ are independent over $K$, since otherwise their shift-stable span would have dimension below $m$.

The independence just proved concerns a particular solution. It should be distinguished from irreducibility of the rational system, which excludes invariant subspaces even for other initial conditions. We need only independence for the diagonal lower bound. The transfer computed in \S\ref{s12.2} is a transfer of the minimal shift space. Combining \S\ref{s7.3} and the upper bound gives $\dg(F_s)=s-1$. In particular the minimal differential equation has a block of size exactly $s-1$ at zero, regardless of its total order.

\subsection{Irreducibility by a shifted congruence}\label{s12.4}
For irreducibility we use the shifted congruence argument of Nguyen-Dang \cite[\S5]{nd}. For a formal variable $t$ put
\[
   w_{n,k}(t)=\left(\frac{n!}{(1+t)_k(1-t)_{n-k}}\right)^s,\qquad
   Y_{n,i}(t)=\sum_{k=0}^n w_{n,k}(t)(k-n/2+t)^{2i}.
\]
Write $Y^{(j)}=[t^{2j}]Y$ for $0\le j<m$. In particular $Y^{(0)}=X$. The deformation and the prime argument follow \cite[\S5]{nd} and \cite{sz} in the first coordinate. The inclusion of all the moments gives a direct proof for this matrix.

\step{Solutions.} In the identity for $\mathcal L_n$ replace $x$ by $k-h+t$. The unsymmetrized term sums to $n^s$ times the sum at $n-1$, plus the $k=n$ endpoint containing $(-t)^s$. The reflected term uses the shift $k\mapsto k-1$ and has endpoint $t^s$ at $k=0$. Their average kills odd columns and gives the preceding even moments modulo $t^s$. Since $2j<s$, each $Y^{(j)}$ solves the same system.

\step{Separation.} For fixed $b\ge0$ and every sufficiently large prime $p$,
\[
            p^{2j}Y^{(j)}_{p+b}
             \equiv 2\binom{s+2j-1}{2j}X_b\pmod p .
\]
Indeed substitute $pt$ for $t$. Each factor $(1\pm pt/l)^{-s}$ in the deformation of $\binom{p+b}k^s$ is integral at $p$ coefficientwise. Only $l=p$ can survive. The terms $b<k<p$ vanish by the ordinary binomial congruence. The two ends $k=u,p+u$, $0\le u\le b$, give $(1-t)^{-s}$ and $(1+t)^{-s}$ times the same summand of $X_b$, since the moment variable has the same reduction at both ends. This proves the formula.

At $b=0$ the first coordinate valuations are $-2j$. This gives independence over $\Q$ on a tail, and hence over $\C$ by rational row reduction. The $m$ solutions therefore form a basis. Indeed a state at any sufficiently large ordinary index determines a tail solution, and the state space there has dimension $m$. No nonzero combination lies in a proper rational subspace transported by the system. Indeed a polynomial row annihilating that combination would, after expansion in a $\Q$-basis of the finitely many products of constants and row coefficients, give a relation $\sum_j P_j(n)Y^{(j)}_n=0$ with rational polynomial rows, some nonzero. Take the largest index $J$ with nonzero row. Multiply at $p+b$ by $p^{2J}$ and reduce. Every term with $j<J$ vanishes modulo $p$ because the scaled vector $p^{2j}Y^{(j)}_{p+b}$ is integral there. The constant $2\binom{s+2J-1}{2J}$ is nonzero modulo all large primes. After clearing the fixed row denominators we obtain $P_J(b)X_b=0$ for every fixed $b$ since the congruence holds for arbitrarily large primes. This contradicts \S\ref{s12.3}. A transported proper nonzero subspace would supply such a combination by choosing initial data in it at a large ordinary integer.\end{proof}

\subsection{Completing the Franel theorem}\label{s12.5}
\begin{proof}[Completion of the proof of Theorem~\ref{mainG}] We have the required rank and width. It remains to exclude invariant projective subvarieties. \step{The system at infinity.} Divide state coordinate $i$ by $n^{2i}$. In the reduction of \S\ref{s12.1} write $x=n\xi$ and divide column $j$ by $n^{s+j}$. At infinity the columns become
\[
                      \operatorname{ev}\big((1/2-\xi)^s\xi^j\big).
\]
The odd columns still have distinct leading degrees $2m,2m+2,\ldots,4m-2$ and nonzero leading coefficients. Hence the low reduction is regular at infinity. For the backward shift the harmless factor $(n/(n-1))^{2i}$ tends to one.

Take $\zeta^s=1$, $\zeta\ne-1$, and write $\xi=(1-\zeta)/(2(1+\zeta))$. The odd columns vanish at $\xi$. The even column $2i$ there is $(1+\zeta)^{-s}\xi^{2i}$. Inverse pairs give the same $\xi^2$, and there are $m$ distinct squares. Their Vandermonde vectors diagonalize the limiting backward matrix, with eigenvalues $\lambda_j^{-1}$ from \S\ref{s12.3}. The forward matrix therefore has the distinct nonzero eigenvalues $\lambda_j$. The last paragraph of \S\ref{s11.3} upgrades the linear irreducibility just proved to every positive iterate.

\step{One distinguished direction.} For odd $s$, at any prime over $2$ in the cyclotomic field, every nontrivial $s$th root $\zeta$ has $1+\zeta$ a unit. Otherwise its reduction would be one, whereas $1+X+\cdots+X^{s-1}$ is nonzero at one in characteristic two. Hence the valuation of $(1+\zeta)^s$ singles out $\zeta=1$. The test at infinity applies.

For even $s$, use the point $n=1/s$. By \S\ref{s12.2} the backward transfer there is a single simple pole of rank one with regular inverse, multiplied at the two ends by regular invertible matrices. Apply \S\ref{s11.4} in the backward direction. We have excluded all proper periodic projective subvarieties in both parities. The width calculation and \S\ref{s11.1} finish the proof of Theorem~\ref{mainG}.\end{proof}

\begin{corollary}[A consequence in every diagonal grade]
For each $d\ge2$ the series $F_{d+1}$ is an explicit rational diagonal of grade exactly $d$ outside every finite Hadamard grade. It has integer coefficients and is algebraic modulo every prime.
\end{corollary}

Indeed Lucas' theorem applied to $\binom{pn+i}{pk+j}$ and summation over both digits gives the Lucas property for every positive power. Use the equation of \S\ref{s8.5}. For comparison $F_1=1/(1-2z)$ and $F_2=(1-4z)^{-1/2}$ have grade pairs $(0,1)$ and $(1,1)$ respectively.

\subsection{Twists and mixed binomial sums}\label{s12.6}
\step{Exact grades for infinite families of twists.} Let $u_n$ be a Franel sequence with $s\ge3$ or one of the fifteen sporadic sequences. Let $d$ be its diagonal grade. For every $j\ge0$,
\[
                  \sum_{n\ge0}\binom{2n}n^j u_n z^n
            \quad\text{has grade pair}\quad(d+j,\infty).
\]
Indeed the twist preserves the projective obstruction and adds $j$ to the forward pole at zero. Multiply the constant-term symbol by $j$ disjoint copies of $2+x+x^{-1}$ for the upper bound. Exactly the same reasoning permits an arbitrary product of the four $H_t$ of \S\ref{s8.8}, with an increase of two per copy.

\step{Mixed sums.} For positive integers $a,b$ write
\[
                U_n(a,b)=\sum_{k=0}^n\binom nk^a\binom{n+k}k^b .
\]
The assertion of infinite Hadamard grade for \emph{all} these sums would be false. At $(1,1)$ the generating series is $(1-6z+z^2)^{-1/2}$ by \S\ref{s8.4} or the calculation below, so the pair is $(1,1)$. The pairs for $(2,1)$ and $(2,2)$ are $(2,\infty)$ and $(3,\infty)$ by \S\ref{s8.3}. At $b=0$ Theorem~\ref{mainG} settles the entire Franel edge.

For $a,b>0$ we have $\dg\le a+b-1$. Use $a-1$ variables $x_i$ and $b$ variables $y_j$. Put
\[
    L=\prod_i(1+x_i)\prod_j(1+y_j)
       \left(1+\prod_i x_i^{-1}\prod_j(1+y_j^{-1})\right).
\]
Then $U_n(a,b)=\CT L^n$. Expanding the last factor supplies $\binom nk$, each $x_i$ gives another such factor, and
\[
       \CT_y(1+y)^n(1+y^{-1})^k=\binom{n+k}k .
\]
Every exponent of each variable is at least $-1$, so multiplying by the product of the variables gives an ordinary polynomial for the rational construction of \S\ref{s8.5}. At $(1,1)$ this specializes to $3+2y+y^{-1}$.

There is also a uniform Lucas identity. In the sum at $pn+i$ write the summation index as $pk+j$. Terms with $j>i$ vanish. If $i+j\ge p$ then the second binomial vanishes modulo $p$ at both the large and digit levels. In the other terms the two binomials separate by Lucas' theorem. Thus $U_{pn+i}\equiv U_n U_i\bmod p$. This gives algebraic reductions for the whole family. It does not decide finite factorization for arbitrary positive $(a,b)$.

In the supplement, \texttt{recurrence-checks.py} tests the displayed recurrences and constant terms at finite indices. These checks are independent of the all-index identities used above.
\section{The minimal differential equation of the Franel series}\label{orders}

\subsection{The full local structure of the Franel series}\label{s18.1}
The simple-pole argument contains more information than a bound on a single logarithm. It recovers the exact differential order of $F_s$ and the Jordan blocks at both ends.

For instance, $F_7$ has a minimal recurrence of order four and a minimal differential equation of order eight, with blocks $6,2$ at zero. The minimum degree of a polynomial recurrence allowing arbitrary shift span is also $N$, by the proof below. The degree question attributed to Bostan in \cite{slides} fixes the \emph{minimum} shift span instead. These minimizations allow different shift spans.

\begin{proof}[Local comparison] A pole of large order gives a long logarithmic chain. To count all the chains simultaneously we retain the whole quotient of the two lattices. \step{A local bound with multiplicities.} At $n=c$ suppose the forward transfer has negative elementary orders $-b_1,\ldots,-b_h$. For any regular singular homogeneous equation of the series, the Jordan module of the local loop at zero for $e^{2\pi i c}$ has a subquotient with block sizes $b_1,\ldots,b_h$. At infinity use the inverse transfer and $e^{-2\pi i c}$.

To prove this, take the local ring $\OO=\C[n]_{(n-c)}$ and lattices $L_\pm$ in the rational shift space, generated respectively by the distant forward and backward shifts of the series, using $r$ consecutive shifts at either end. Thus the target quotient $L_+/(L_+\cap L_-)$ has elementary lengths $b_i$. On the free basis of $L_+$ represented by $z^j f$ for $r$ successive large negative $j$, take the functionals
\[
                 g\longmapsto [z^c(\log z)^0]\,z^j g
\]
on the local solution space, supported on the indicated eigenspace. Extend $\OO$-linearly with $n-c$ acting on functionals by precomposition with the nilpotent logarithm of the unipotent part of monodromy divided by $2\pi i$. Indeed continuation translates $\log z$ by $2\pi i$, so after removal of the scalar eigenvalue its logarithm divided by $2\pi i$ acts by differentiation of the log polynomial. At exponent $c$, applying $\theta-c$ has exactly that effect. At infinity use $u=1/z$ and exponent $-c$, so $\theta-c$ acts by the negative of this derivative. Neither changing the sign nor passing to the dual changes the block sizes. Thus applying a polynomial in $n$ represents applying it in $\theta$. Local denominators act invertibly.

\subsection{From local solutions to elementary orders}\label{s18.2}
An element in the kernel of this map belongs to $L_-$. After clearing unit denominators its expression $Dg$ has zero constant log coefficient at $z^c$ for every local solution $g$. Apply this also to all continuations about zero. Since the resulting polynomial in the winding number vanishes identically, all log coefficients at $c$ vanish. Kill every other exponent below a large cutoff by a polynomial in $\theta$ that is a unit at $c$, using sufficiently high multiplicities. The Wronskian and truncated inversion argument of \S\ref{s7.3} gives membership in $L_-$. Hence the image of the functional map surjects onto the desired quotient. At infinity invert the coordinate and change the sign of $\theta$. This proves the bound in \S\ref{s18.1}. No extension of the map from a chosen free basis to arbitrary presentations of the whole shift space was needed.\end{proof}

\begin{proof}[Elementary orders of the moment transfer] We compute the least order of each size of minor. Cancellation among the apparent leading terms is the point to exclude. \step{Computing the elementary orders.} Write $A(n)=B(n)^{-1}$ in the original, unscaled moment basis of \S\ref{s12.1}. We prove that at $n=0$ the elementary orders of $A$ are exactly
\[
                             4i-(s-1),\qquad 0\le i<m .
\]
For each $i$ solve the constant linear problem
\[
       \operatorname{ev}\big((1/2-\xi)^s f_i(\xi)\big)=\xi^{2i},
           \qquad \deg f_i\le s-1 .
\]
Existence and uniqueness follow from \S\ref{s12.1} at $n=1$ by translating the argument. For odd $s$ the possible term of degree $s$ vanishes by comparing degree $2s$. Put $c_{ij}=[\xi^j]f_i$. Undoing the scaling and taking even coefficients in the argument $u$ as in \S\ref{s12.2} gives
\[
            A_{i\ell}(n)=
          \sum_{j=0}^{s-1} n^{2i} c_{ij}\,n^{-j}
                \binom{j}{2\ell}(-1/2)^{j-2\ell}.
\]
Indeed $n^{2i-s} f_i((u-1/2)/n)$ solves the problem with right side $x^{2i}$ in $\mathcal L_n$, and the backward matrix includes division by $n^s$. The binomial is zero when $2\ell>j$.

\step{Which columns matter?} In descending order of $j$, the possible independent columns of $(c_{ij})$ occur only at $j=s-1,s-3,\ldots$. For each omitted $j=s-2,s-4,\ldots\ge0$, the coefficient of degree $s+j$ in $(1/2-\xi)^sf_i$ is zero. Its degree is even and above $2m-2$, and it expresses that column in terms of earlier ones. Consequently any $h$ independent columns have sum of indices at most $\sum_{b=0}^{h-1}(s-1-2b)$, with equality only for this initial set of pivots.

\subsection{Why the leading minors survive}\label{s18.3}
Take the first $h$ rows and those first $h$ pivot columns. The resulting minor of $(c_{ij})$ is nonzero. Otherwise a nonzero combination $f$ of $f_0,\ldots,f_{h-1}$ would have degree at most $s-1-2h$ by the column relations. The polynomial $(1/2-\xi)^s f(\xi)$ has at most $h$ even monomials by construction. It has at most $s-h$ odd monomials by degree. Yet a nonzero polynomial with at most $s$ monomials cannot have a root of order $s$ at $1/2$. Applying successive Euler derivatives there gives a Vandermonde system on its distinct exponents.

The corresponding minor in the binomial matrix, taking $0\le\ell<h$, is also nonzero. Remove the nonzero row and column factors and reverse the rows. We need
\[
                     \det\left[\binom{b+2i}{2\ell}\right]_{0\le i,\ell<h}>0,
                             \qquad b=s-2h+1\ge0.
\]
We use the lattice-path determinant argument of Gessel and Viennot \cite{gv}. In the directed lattice with steps $(1,0),(1,1)$ the entries count paths from $(-b-2i,0)$ to $(0,2\ell)$. Intersecting families cancel in the determinant by exchanging tails of the first pair at the first shared vertex, using a fixed topological order. A disjoint family can only pair in order, since at the start of each shorter path a longer one must already be strictly higher. Sending each path up for $2i$ steps and then horizontally for $b$ steps gives a disjoint family.
Figure~\ref{lattice} shows how the common horizontal length enters the determinant. The order in which the paths leave the horizontal axis matters, since no crossing is allowed after cancellation.
\begin{figure}[htbp]\centering
\begin{tikzpicture}[x=.94cm,y=.55cm,font=\footnotesize]
\draw[gray!32,step=1] (-6,0) grid (0,4);
\foreach \i in {0,1,2}{
\draw[very thick,teal!75!black] ({-2-2*\i},0)--(-2,{2*\i})--(0,{2*\i});
\fill ({-2-2*\i},0) circle (2pt) node[below=3pt] {$i=\i$};
\fill (0,{2*\i}) circle (2pt) node[right] {$\ell=\i$};}
\draw[<->] (-2,4.68)--(0,4.68) node[midway,above] {$b$};
\end{tikzpicture}
\caption{The surviving family for $h=3$ and $b=2$. The path from the $i$th source takes all $2i$ upward steps first. When a shorter path begins, the longer one is already strictly above it.}\label{lattice}
\end{figure}

To read off the orders, separate the three matrices in the formula for $A_{i\ell}$, including the row powers $n^{2i}$ and the intermediate powers $n^{-j}$. A term with row set $I$ and intermediate set $J$ has exponent $2\sum_{i\in I} i-\sum_{j\in J} j$. This separates the minimization over rows from the maximization over independent columns. By Cauchy--Binet in \S\ref{s18.2}, every $h$-minor of $A$ has order at least
\[
               \sum_{i=0}^{h-1}2i-\sum_{i=0}^{h-1}(s-1-2i)
                      =\sum_{i=0}^{h-1}(4i-s+1).
\]
For the first $h$ rows and columns the unique term of that order is nonzero by the two preceding paragraphs. Taking successive differences gives precisely the asserted elementary orders.\end{proof}

\step{Lower bound and end spectra.} All other integral transfers are invertible locally. Thus \S\ref{s18.1} supplies the lower bound $N$ at zero. At infinity the integer class contributes $\sum_i\max(-a_i,0)$. For even $s$ the backward poles at $j/s$ from \S\ref{s12.2} supply $m$ further simple blocks. The inverse phases form the same set as the phases displayed in Theorem~\ref{mainJ}. Since $\sum_i a_i$ is zero for odd $s$ and $m$ for even $s$, this second bound is again $N$. Summing the positive arithmetic progression in the four residue classes of $s$ gives the floor formula. Equality in dimension at each end forces the subquotients to fill the respective solution spaces.

\subsection{Closing the differential order bound}\label{s18.4}
\begin{proof}[Upper bound and completion of Theorem~\ref{mainJ}] We allow the shift span to grow and bound the dimension used by the polar parts at each step. Set $e=(1,0,\ldots,0)$ and $V_j(n)=e A(n+j)\cdots A(n+1)$, with $V_0=e$. Thus $V_j(n)X_n=X_{n+j,0}$ for $n\ge0$. Each $V_j$ is bounded at infinity by the scaled matrix of \S\ref{s12.5}. Indeed passing back from the scaled input divides coordinate $i$ by $n^{2i}$, and the output is unscaled in coordinate zero. By \S\ref{s12.2} and the determinant, $A$ has no finite pole except zero.

\step{Counting polar parts.} Consider $n^i V_j(n)$ for $0\le i\le D$, $0\le j\le L$. At $n=-k$ with $1\le k\le L$ the terms with $j<k$ are regular. For $j\ge k$ the only singular step is $A(n+k)$. All their rows lie in the local lattice of that step followed on the right by a common regular invertible matrix. Modulo regular rows the dimension is at most $N$, the sum of negative elementary orders in absolute value. Hence all these vectors span dimension at most
\[
                             m(D+1)+LN
\]
by partial fractions and the bound on polynomial parts at infinity. For $D=N$ and $L=(m-1)(N+1)$ this is strictly less than $(D+1)(L+1)$. We obtain a nonzero rational row relation $\sum_{j=0}^L p_j(n)V_j(n)=0$ with polynomial degrees at most $N$. All coefficients can be found by rational linear algebra.

\step{No polynomial forcing.} Extend the sequence by zero at negative indices. To check the relation at $n=-k$, $1\le k\le L$, set $t=n+k$ and
\[
                         W(t)=\sum_{j=k}^L p_j(t-k)V_{j-k}(t).
\]
This row is regular at zero. The relation implies that $W(t)A(t)$ is regular there by removing the common invertible right factor. The coefficient of $t^{1-s}$ in $A(t)$ has image exactly the line of $X_0=e^{\mathsf t}$, by the formula of \S\ref{s18.2} and its first pivot. Therefore $W(0)X_0=0$. This is exactly the zero-extended recurrence at $-k$. The other negative indices are automatic.

The nonzero operator $\sum_j p_j(\theta) z^{-j}$ kills $F_s$ without boundary terms. Its order is at most $N$, proving equality and the two Jordan descriptions. Finally an arbitrary tail recurrence of degree $D$ gives the same rational row relation by independence in \S\ref{s12.3}. The boundary argument makes it a homogeneous equation of order at most $D$. This proves the assertion on recurrence degree as well.\end{proof}

\subsection{Exact checks at small powers}
One can check the local orders without choosing the pivot columns of \S\ref{s18.2}. Form the full matrix $L$ of $\mathcal L_n$ with columns indexed by the powers of $u$ and rows by the even powers of $x$, starting at zero. Inverting this matrix gives
\[
       n^{s-1} A_{i\ell}(n)=n^{2s-1}(L^{-1})_{2\ell,i}.
\]
The factor $n^s$ undoes the normalization of the backward moments. The program \texttt{elementary-orders.py} computes the Smith form of this polynomial matrix over $\Q[n]$ for $3\le s\le10$ and subtracts $s-1$ from each order at zero. This tests the leading-minor calculation independently of its choice of pivots.

The general argument allows the shift span to increase until the count of unknowns exceeds the count of conditions. For the first six powers, the files \texttt{franel-relations.json} and \texttt{franel-certificates.py} supply and verify concrete relations. The checks concern polynomial identities, so their length is determined by a degree bound.
\begin{center}\small\begin{tabular}{lrrrrrr}
\toprule
Power $s$&3&4&5&6&7&8\\\midrule
Differential order $N$&2&3&4&6&8&10\\
Shift span of certificate&2&2&5&6&12&15\\
Exact evaluation points&11&14&45&61&153&206\\
\bottomrule
\end{tabular}
\end{center}
The file lists shifts in increasing order and, within each shift, coefficients in increasing degree. The program evaluates the entire row relation of Section~\ref{s18.4}. Clearing $\prod_{k=1}^L(n+k)^{s-1}$ leaves degree at most $N+L(2m-2+s-1)$ by Section~\ref{s18.2}. The number of points is one greater. The tests thus certify these row identities identically and check every negative boundary index separately. The all-$s$ argument of Section~\ref{orders} needs no computation.

\section{Addition and ordinary multiplication by rational functions}\label{operations}
Put $A=\sum_{n\ge0}(3n)!z^n/(n!)^3$ and $B=(1-27z)^{-1}$. Then
\[
                    \hg(A)=2,\qquad \hg(A+B)=\hg(AB)=\infty .
\]
In particular addition of a rational series and ordinary multiplication by a rational series can each take finite grade to infinity.

\subsection{Addition and ordinary multiplication}\label{s9.1}
For Theorem~\ref{mainC} rescale $z$ to $z/27$, preserving grade. Set
\[
 u_n=\frac{(3n)!}{27^n(n!)^3}=\frac{(1/3)_n(2/3)_n}{(n!)^2},
 \quad f_n=1+u_n\quad\text{or}\quad f_n=\sum_{i=0}^n u_i,\quad t_n=f_n/u_n .
\]
Include $u,1/u$ in the sequence ring. Write $R_j(n)=u_{n+j}/u_n$. Then for any $l>0$
\[
 \tau t=a t+b,\qquad a=1/R_l,\qquad b=\begin{cases}
 1-1/R_l &\text{for }A+B,\\
 (R_1+\cdots+R_l)/R_l &\text{for }AB .
 \end{cases}
\]
Each $R_l$ has total signed order one in the class $1/3\bmod l\Z$ of parameters $c$ in $n+c$. A rational shift quotient $d(n+l)/d(n)$ has total order zero in every class by telescoping. In particular no nonzero power of $R_l$ is such a quotient.

On each component $t$ is transcendental over $K$. Otherwise \S\ref{s6.1} makes it rational on a progression. In the first case this forces $u_n=1/(t_n-1)$ rational there, contradicting the shift quotient test. In the second case $(n+1)u_n$ tends to a positive constant by its successive ratios $1+O(n^{-2})$. Consequently $t_n\sim n\log n$, impossible for a rational function on a progression.

\step{Branch sets.} A finite invariant set of points with finite coordinates in $k$ satisfies $\tau S=aS+b$ by transporting $t-\alpha$. In checking branch points we use the extension of $\tau$ to $k$ and $Lk$ simultaneously. Ramification indices are preserved by field isomorphisms. Such a branch set is Galois stable over $K$, as is the union of the geometric points in any finite orbit of closed points.

For $AB$, a nonempty such set would have mean $c\in K$ with $\tau c=ac+b$. Then $c(n)u_n-\sum_{i=0}^n u_i$ would be constant on each progression of step $l$, again forcing $c(n)\sim n\log n$. Thus there are no finite branch points, and $Lk=k(t)$ since the affine line has no nontrivial connected finite \'etale cover in characteristic zero.

For $A+B$, write $x=t-1$. Thus $\tau x=x/R_l$. For any nonempty invariant finite set of $s$ nonzero finite $x$-coordinates stable under Galois, its product $c\in K^\times$ would satisfy $\tau c/c=R_l^{-s}$. This is impossible. Only $0,\infty$ in the $x$ coordinate can branch. In both applications $P=(t=0)$ has infinite orbit and \eqref{e10} holds because $f=ut$ and the affine action fixes infinity.

\subsection{Descent from two branch points}\label{s9.2}
We finish the $A+B$ case. A connected degree-$d$ cover of the multiplicative group over an algebraically closed field of characteristic zero has the form $y^d=x$. For instance, after identifying $k$ abstractly with $\C$ by transcendence bases, a single cycle generates the transitive monodromy on the punctured plane. Pullback by $x=y^d$ trivializes it. The resulting single-valued algebraic functions are rational by meromorphic extension at $0,\infty$. Equality of degrees gives the assertion.

Consequently $Lk$ contains $y$ with $y^d=x$. Write $y=\sum_i c_i e_i$ with the $e_i\in L$ independent over $K$, $c_i\in k$, $c_1\ne0$. This is possible since $L\otimes_K k$ is a field, being a union of fields over finite constant extensions. Every automorphism of $k/K$ sends $y$ to a root of unity times $y$, and the $e_i$ remain independent. Hence $c_i/c_1\in K$ and $v=y/c_1\in L$. It satisfies
\[
 v^d=Cx,\quad C=c_1^{-d}\in L\cap k=K,\qquad
 (\tau v/v)^d=(\tau C/C)/R_l .
\]
The quotient $\tau v/v$ belongs to $K$ by relative closure in $E$. The signed order of the right side in the class $1/3\bmod l\Z$ is $-1$. It is divisible by $d$, so $d=1$. This proves the required relative closure. Section~\ref{s6.2} applies to both sequences.

\step{Why the next step concerns primes.} If all but one factor on a progression have rational ratio, remove their geometric scales and rational multipliers. Each nonempty interlacing datum contributes a factor of $p$ at index $p-J$ for every sufficiently large prime. If the target there is a unit, the one remaining series would have denominators divisible by infinitely many primes. Section~\ref{s9.3} proves this implication including the issue of complex coefficients.

The restriction on a target $f$ is particularly simple. For each fixed $m,J\ge1$ and $0\le r<m$, write $C=mJ-r$. We need
\[
             v_p(f_{mp-C})=0\qquad\text{for all sufficiently large primes }p. \tag{4}\label{e12}
\]
The finite exceptional set may depend on $m,r,J$.

\subsection{When a finite product forces algebraicity}\label{s9.3}
\begin{lemma}[Prime test]
Let $f$ be an eventually nonzero rational sequence satisfying \eqref{e12}. Suppose any proposed product of algebraic sequences for $f$ admits the conclusion of the factor lemma. Then its generating series is either algebraic or of infinite Hadamard grade.
\end{lemma}

\begin{proof}
Suppose the product exists. Fix one of the common progressions and put $F_j=f_{mj+r}$. Reserve the possible exceptional factor $Y_j$, or any one factor if all have rational ratio. Each other factor is algebraic on this progression. By \S\ref{s4.1}--\S\ref{s4.2} the product of these other factors on a tail has the form
\[
            \lambda^j R(j)b_j,\qquad
 b_j=\prod_{\nu=1}^s b^{(\nu)}_j,\qquad R\in\C(j)^\times ,
\]
where each $b^{(\nu)}$ is a representative quotient with nonempty admissible data. All $b_j$ are rational. The empty product is allowed.

Writing $R=U/V$, algebraicity of $Y_j$ as a coefficient sequence implies algebraicity of the series with coefficients $V(j)F_j/b_j=U(j)\lambda^j Y_j$ on a tail, by the Euler derivative and rescaling. We may replace $V$ by a nonzero polynomial $P_1$ with rational coefficients. Indeed, among polynomials of degree at most $\deg V$ those giving algebraic series form a complex vector space invariant under every automorphism of $\C/\Q$. Its unique reduced row-echelon basis is rational since the common fixed field is $\Q$. A series with rational coefficients algebraic over $\C(z)$ is algebraic over $\Q(z)$ by taking ranks on finite minors of the coefficient vectors of $z^iF^j$ in a polynomial relation. By Eisenstein's denominator theorem its coefficients are $p$-integral outside a fixed finite set.

Choose $J\ge1$ with $P_1(-J)\ne0$. At $j=p-J$ and $p$ sufficiently large, $P_1(j)$ is a $p$-unit. So is $(1)_j$. For each nonintegral rational $a\in(0,1)$ the product $(a)_j$ has valuation exactly one. In fact for $a=c/d$ the list $c+di$ with $0\le i<p$ has exactly one multiple of $p$, smaller than $p^2$ for large $p$. None of its last $J$ entries is divisible by $p$ since $c-di'\ne0$ for $1\le i'\le J$. An admissible quotient has exactly one more nonintegral upper than nonintegral lower. Thus
\[
                 v_p(b_{p-J})=s,\qquad
 v_p\!\left(P_1(p-J)F_{p-J}/b_{p-J}\right)=-s
\]
by \eqref{e12}. Hence $s=0$. Each of the other factors has empty data and is a polynomial times a geometric progression by the empty-data case in \S\ref{s4.2}. Multiplying $Y_j$ by such a sequence preserves algebraicity. Thus $F_j$ has algebraic series for each residue class. Interleaving proves the claim.\end{proof}

\step{Relation to the recurrence criterion.} For the classical Ap\'ery numbers for $\zeta(3)$, \eqref{e12} also follows from the Lucas congruence \cite{gessel} and reflection. For $0\le b<p$ one has $\binom bk\binom{b+k}k=(-1)^k\binom bk\binom{-1-b}k$ for $0\le k<p$. The square is invariant modulo $p$ under $b\mapsto p-1-b$. Summation gives $a_{mp-C}\equiv a_{m-1}a_{C-1}$ for $p>C$, with positive right side independent of $p$. Section~\ref{s8.4} explains why the same test cannot cover the entire list.

\subsection{The two rational perturbations}\label{s9.4}
\begin{proof}[Proof of Theorem~\ref{mainC}] We check the same prime test for a single coefficient and for its partial sum. For the sequences of \S\ref{s9.1} it remains to verify \eqref{e12}. Fix $m,J\ge1$ and $0\le r<m$. Write $n=m(p-J)+r=mp-C$ with $C=mJ-r>0$. For large $p$, the factorials in $u_n$ contain no multiples of $p^2$, and
\[
                 v_p(u_{mp-C})=(3m-1)-3(m-1)=2 .
\]
We show $f_{mp-C}$ is a $p$-unit in both cases. This is immediate for $1+u$. For the partial sum, the multinomial expansion in characteristic $p$ gives
\[
     u_{ap+b}\equiv u_a u_b\pmod p\qquad(0\le b<p,\ p>3).
\]
Indeed in $(X+Y+Z)^{3ap+3b}$ extract equal exponents $ap+b$. In the second factor of degree $3b$ each exponent must be at least $b$ and congruent to $b$, hence equals $b$. The first factor is a polynomial in the $p$-th powers. Fermat's identity handles the scaling by $27$.

For $b<p$, reduce the upper parameters $1/3,2/3$ to $-s,-t$ modulo $p$ with $s,t\in[0,p-1]$. Then $s+t=p-1$ and
\[
 \sum_{b=0}^{p-1}u_b
   \equiv \sum_b\binom{s}{b}\binom{t}{b}
   =\binom{p-1}{s}\equiv(-1)^s\pmod p
\]
by coefficient extraction in $(1+x)^s(1+x)^t$. The omitted final $C-1$ terms of the last block are zero modulo $p$ since $u_b\equiv0$ for $p/3<b<p$. Hence
\[
         \sum_{i=0}^{mp-C}u_i\equiv
         (-1)^s\sum_{a=0}^{m-1}u_a\not\equiv0\pmod p
\]
for sufficiently large $p$, the last sum being a fixed positive rational number.

The order of the quantifiers matters here. The prefix on the right depends on $m$. At $m=2$ it equals $11/9$, so the prime $11$ must be allowed as an exception when the displayed congruence applies. No uniform lower bound on the good primes over all $m$ is needed.

\step{Conclusion for Theorem~\ref{mainC}.} The two binomial series $(1-z)^{-1/3},(1-z)^{-2/3}$ give $A(z/27)$ by Hadamard product. Its signed data have height two, so the integer-class count of \S\ref{s1} excludes grade one. Since $B$ is nonzero rational, algebraicity of $A+B$ or $AB$ would imply algebraicity of $A$. The factor lemma and the prime test give
\[
             \hg(A)=2,\qquad \hg(A+B)=\hg(AB)=\infty .
\]
All grade assertions are unchanged on undoing the rescaling.\end{proof}

\subsection{Failure of closure under rational operations}\label{s9.5}
The proof in \S\ref{s9.1}--\S\ref{s9.4} applies to the normalized sequences and then reverses the change of scale. The reverse operations also take infinite grade back to grade two. Add $-B$ to the sum or multiply the product by $1-27z$. Thus the union of the finite Hadamard grades is not a vector space. These are the questions on arithmetic operations in Allouche and Mend\`es France \cite[pp.\ 9--10 of the preprint]{amf}.

\step{Why the two examples still matter.} The fifteen series in \S\ref{s8.3} already answer the question about reductions at every prime and establish strict inclusion. The use of a rational perturbation here isolates a different property. It gives two ways of leaving the class while starting with the \emph{same} grade-two series and using the \emph{same} rational operand.

The identities
\[
 \begin{aligned}
 A+B&=\diag\left(\frac{1}{1-X-Y-Z}+\frac{1}{1-27XYZ}\right),\\[3pt]
 AB&=\diag\left(\frac{1}{(1-X-Y-Z)(1-27XYZ)}\right)
 \end{aligned}
\]
follow by the multinomial theorem and ordinary convolution. Thus both operations preserve membership in the class of rational diagonals in these examples. Each of the three series $A,A+B,AB$ has diagonal grade exactly two, since none is algebraic and each has a three-variable representative.

\step{Context.} Adamczewski, Bostan and Caruso \cite{abc,abc2} study quantitative algebraicity of reductions of diagonals and Hadamard products. Here a single digit identity suffices for the reduction statement in \S\ref{s8.5}. The obstruction in \S\ref{s9.3} concerns denominators after \emph{dividing} coefficients on a progression by those of a proposed factor.

\section{Open problems}\label{open}

\step{Mixed binomial sums.} Can one determine both grades of the mixed sums in \S\ref{s12.6} for arbitrary positive exponents? The Delannoy case already shows why a uniform assertion of infinite grade would fail.

\step{Calabi--Yau operators.} Which of the tests of Sections~\ref{three} and \ref{projective} apply to the full AESZ tables of Almkvist, van Enckevort, van Straten and Zudilin \cite{aesz}? Even in the degree-two catalogue, the lower bound in the 24 cases of \S\ref{s8.9} is conditional on a rational diagonal representation.

\step{Intermediate grades.} Which pairs $(d,k)$ with $2\le d\le k<\infty$ occur? The families in Theorem~\ref{mainP} realize equality and Theorem~\ref{mainG} realizes infinite Hadamard grade. For a finite value strictly above $d$, one would have to rule out short factorizations while retaining a longer one.

\small
\bibliographystyle{plain}
\bibliography{references}
\end{document}